\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{booktabs,graphicx,enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The spin-generated conformal field theory of the critical three-state Potts model},pdfauthor={Yan Ru Pei},pdfkeywords={three-state Potts model, random-cluster model, conformal field theory, Virasoro algebra, conformal loop ensemble}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{\bfseries The spin-generated conformal field theory\\of the critical three-state Potts model}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 16, 2026\\[3pt]\small\DOI{10.5281/zenodo.25277965}}
\begin{document}
\maketitle
\begin{abstract}
We study the plane correlations of order spins in the critical three-state Potts model on the square lattice. Under the stated loop convergence, joint field, geometric and chiral inputs, we identify the theory generated by these spins on the sphere with the charge-conjugation full field algebra of the three-state Potts extension at central charge 4/5. A loop observable bounds the norm of the spin Ward functional. Positivity of the descendant Gram forms then fixes the stress normalization. A growth bound on chiral blocks reduces the primary spectrum to projections of spin pairs, and the four-point braid action fixes the \(D_4\) multiplicities. Comparison of the charged four-point functions fixes one common normalization for the separated spin moments and for the products in finite-energy matrix elements. We take the mesh limit before extracting fields from continuum collisions.
\end{abstract}
\section{From lattice spins to sphere products}

A three-state spin has two nonconstant Fourier modes, the clock variable
and its conjugate. Knowing their joint scaling limit gives a family of
functions of marked points. Which local fields can be extracted from that
family? In particular, the proposed spectrum of the critical Potts theory
contains distinct primary fields at the same conformal weights. Knowing
which weights are possible does not count these fields or fix their
couplings.

We consider the ferromagnetic Potts model on the square lattice in the
critical full plane. In random-cluster notation the edge parameter is
\(\sqrt{3}/(1+\sqrt{3})\). We use the unit two-point normalization in
Section~\ref{rad:fk}. The spin sector is generated by separated spin words
in a disk, modulo the null space of the reflected pairing, followed by
completion. For local products we use the algebraic sum of finite-energy
spaces. Insertions of new fields mean coefficients of continuum clusters,
tested at exterior points. Mesh tends to zero first. These conventions also
specify which sense of conformal field theory is at issue here.

Write \(L_b=L(4/5,b)\) for the irreducible positive-energy Virasoro
module with highest weight \(b\), and write \(W=L_0\oplus L_3\) for
the simple Potts extension. A prime denotes the graded contragredient.
We use the following inputs.
\begin{enumerate}
\item We use the critical FK plane limit of \cite[Theorem~1.1(ii)]{OAI},
the point limits and quantitative comparisons in Section~\ref{rad:fk}
and the joint, geometric and counting hypotheses
\ref{ward:geometry}, \ref{ward:joint} and \ref{ward:palm}. In particular,
the joint law of the plane loops and the magnetization is needed for
conditioning. The plane loop law alone would not specify that coupling.
\item We use the loop-measure identities in Section~\ref{ward:bound},
the representation and analytic chiral inputs in
Sections~\ref{vir:spectrum} and~\ref{paths:blocks}, and the rational
extension and full-field construction recalled in
Section~\ref{match:reference}. The chiral results are applied to ordinary
simple modules in a fixed choice of local coordinates.
\end{enumerate}

\begin{theorem}\label{main:three}
Under these inputs, the spin-generated theory in the plane carries two
commuting Virasoro actions with central charge \(4/5\). Its finite-energy
space, with its normalized sphere amplitudes and products, identifies with
the charge-conjugation full field algebra
\[
                \bigoplus_{M\in{\rm Irr}(W)} M\otimes M'.
\]
There are twelve joint Virasoro primary lines after resolving charge.
The neutral pairs of weights are
\(\{0,3\}^2\) and \(\{2/5,7/5\}^2\), each once.
At each of \((1/15,1/15)\) and \((2/3,2/3)\) there is one line of
each nonzero charge. The spins are the two lowest charged primaries.
The centered neutral spin pair produces the unit thermal primary of
dimension \(4/5\). The identification gives all separated spin
correlations and every product tested between finite-energy states in a
single choice of bases.
\end{theorem}

The critical Potts spectrum and its extended algebra have a long history.
We follow the continuum conventions of \cite[Section~2]{FS}. For
the spin combinations of four-point connectivities, see
\cite[Section~4.5 and Appendix~C.2]{PRS}. Our concern is the implication
from the lattice scaling inputs to this particular continuum theory.
The starting point for the spin moments and the random field is
\cite{T6}. The plane convergence theorem \cite{OAI} is used as a
cited input. We do not prove it here.

The proof has two parts. First, covariance of a centered pair tests the
thermal scale. An angular projection of a spin pair and an angular
observable of loops then give two candidates for stress. The loop
observable controls a norm from above, and the descendant Gram
inequalities give the matching lower bound. These steps determine a
Virasoro representation before any rational spectrum is assumed.
Second, a growth estimate confines the primary projections to very short
spin words. The braid action on three charge assignments resolves the
multiplicities. Cancelling one channel in a charged four-point function
then matches the normalization of the full algebra. Sections
\ref{match:reference}--\ref{match:support} give the product prescription
and the support of the three-point couplings.

The theorem concerns the spin-generated sphere theory. It leaves open
which microscopic bond observables converge jointly to the extracted
fields, the torus scaling limit and the operators required by the separate
geometric FK events.

\section{Square-lattice inputs and the neutral pair estimate}
\label{rad:fk}

We work at the critical point of the square-lattice random-cluster
model with \(q=3\), coupled to clock spins by Edwards--Sokal. Set
\(d=2/15\), \(h=d/2=1/15\), and \(a=4/5\). The two nonzero charges
are denoted by \(+\) and \(-\). If the clock spin at a lattice site is
\(\omega\), where \(\omega^3=1\), its charge \(-\) version is
\(\bar\omega\). For mesh \(1/M\), the point-spin normalizing factor is
\((\sqrt{C_2}\pi(M))^{-1}\), where \(\pi(s)\) is the plane one-arm
probability to Euclidean radius \(s\) in the convention of \cite{T6} (at fixed-factor precision we also use squares), and \(C_2\) is the two-point
amplitude in one-arm normalization. For distinct sites, write
\(S(X)\) for the correlation of the continuum spin word \(X\). Thus
\[
 S(\sigma^+(x)\sigma^-(y))=|x-y|^{-2d}.
\]
At each lattice mesh the unnormalized expectation of a spin word is the
probability that every occupied cluster has total marked charge zero
modulo three. This event is increasing, since neutral blocks can merge.

We use the whole-plane nested loop convergence in
\cite[Theorem~1.1(ii)]{OAI} at parameter \(\kappa=24/5\).
The point limits used below are those of
\cite[Theorems~1.1 and 3.1, Proposition~4.1 and the proof of
Theorem~1.1 in Section~3]{T6}.
They exist along arbitrary lattice approximations to distinct points.
They are continuous on distinct tuples and covariant under global
M\"obius maps, with a factor \(|g'|^d\) at each spin, and have line
reflection and charge reversal symmetry. The charged three-point
amplitude for equal charges is denoted by \(K=C_3/C_2^{3/2}\), with
\(C_3\) in one-arm normalization as in \cite[Proposition~4.1]{T6}.
We use \(\pi(uM)/\pi(M)\to u^{-d}\) for every fixed \(u>0\).

Write \(\alpha(s,L)\) for the alternating four-arm probability and
\(\Delta(s,L)\) for the FK crossing boost between radii \(s,L\).
We use the spatial Markov and monotonicity properties, positive
association, and buffered comparison under arbitrary boundary conditions
from \cite[Theorem~2.1 and Propositions~2.3, 2.6 and 2.9]{DM}.
Uniform crossing bounds in discrete quads under arbitrary boundary
conditions are from \cite[Theorem~1.2]{DMT}. In particular absence of
an open surrounding circuit between radii \(s,L\) has probability
\(O((s/L)^c)\) for some \(c>0\), by testing buffered dyadic annuli.
For \(s\le m\le L\) we use
\begin{equation}\label{rad:mix}
 \begin{split}
 \alpha(s,L)&\le C(s/L)^\delta\Delta(s,L),\\
 \Delta(s,m)\Delta(m,L)&\asymp\Delta(s,L)
 \end{split}
\end{equation}
with \(\delta>0\), arm quasi-multiplicativity, and comparison under
bounded changes of radii
\cite[Theorem~1.6, Proposition~1.8 and (1.15)--(1.17)]{DM}
\cite[Proposition~6.3]{DMT}.
For events \(E,F\) supported inside \(\Lambda_s\) and outside
\(\Lambda_L\), respectively, with \(L\ge 2s\),
\begin{equation}\label{rad:relmix}
 |\operatorname{Cov}(1_E,1_F)|
 \le C\Delta(s,L)\mathbb P(E)\mathbb P(F).
\end{equation}
Here \(\Lambda_s\) is a square of lattice radius \(s\) and the
estimate is translation invariant \cite[(1.18)]{DM}. In particular,
a bounded number of arm events in separated annuli and point boxes
cost at most a constant times the product of their probabilities.
For each region use a buffered enclosing square and condition on the
complement, or apply \eqref{rad:relmix} successively to nested regions.
The mixing exponent is used in the fixed-ratio form
\begin{equation}\label{rad:thermalmix}
 c u^a\le\liminf_{L\to\infty}\Delta(uL,L)
 \le\limsup_{L\to\infty}\Delta(uL,L)\le C u^a
\end{equation}
with constants uniform over sufficiently small fixed \(u>0\)
\cite[Theorem~1.1, (3)]{Mix}. All references to numbered equations of
\cite{DM} use arXiv:2011.15090v1 unless specified otherwise.

\begin{proposition}\label{rad:pairbound}
Let \(Y\) be a word at \(n\) distinct points \(z_j\) away from \(x\),
and put \(D=\min_j|z_j-x|\) and \(t=|x-y|/D\). For sufficiently
small \(t\) and either charge \(k\), the quantity
\begin{equation}\label{rad:centered}
 |x-y|^{2d}S(\sigma^k(x)\sigma^{-k}(y)Y)-S(Y)
\end{equation}
is between \(0\) and \(CD^{-nd}t^a\). If \(Y\) is an
opposite-charge pair, it is at least \(cD^{-2d}t^a\) with \(c>0\).
The constants are uniform on compact sets of rescaled separated
spectator configurations. For the empty word the centered expression
is zero.
\end{proposition}

\begin{proof}
We can assume the total spectator charge is zero. Use lattice units
temporarily. Set \(s=|x-y|\) and \(L=\min_j|z_j-x|\), and let \(A\)
be the connection of \(x\) to \(y\), \(B\) cluster neutrality of the
spectators alone, and \(Z\) cluster neutrality of all the marks. The
identity \(A\cap Z=A\cap B\) gives
\begin{equation}\label{rad:neutralidentity}
 \mathbb P(Z)-\mathbb P(A)\mathbb P(B)
 =\operatorname{Cov}(1_A,1_B)+\mathbb P(Z\setminus A).
\end{equation}
Both terms are nonnegative. Set \(Q=\pi(s)^2\pi(L)^n\).
On \(Z\setminus A\) the two inner marks lie in distinct clusters
reaching spectators. Two unjoined primal traversals of an annulus
force two separating dual traversals. Indeed, cut along the two
disjoint simple primal crossings and apply planar crossing duality
in each of the two remaining quadrilaterals, shortening the annulus
by fixed factors to take account of its lattice boundaries. Here this
yields four alternating arms between scales comparable to \(s\) and
\(L\). Each mark also has a one-arm event in a small box, since its
cluster contains another mark. Use buffered annuli and boxes to
bound \(\mathbb P(Z\setminus A)\) by \(CQ\alpha(s,L)\).

For the covariance use radii \(s_i=2^i s\), ending at \(s_m\)
comparable to a small fixed fraction of \(L\). Split \(A\) into
increments \(A_i\) of first connection inside \(\Lambda_{s_i}\) as
\(i\) increases, with the final test unrestricted. Split \(B\)
into increments \(B_j\) of first neutrality outside
\(\Lambda_{s_j}\) as \(j\) decreases, with the final test
unrestricted. Exterior neutrality is increasing as edges are restored.
On \(A_i\) for \(i>0\), each point reaches the boundary of the
preceding square in a separate component, giving four arms between
order \(s\) and order \(s_i\). On \(B_j\) for \(j<m\) there are
two distinct non-neutral exterior components joined after restoration
of edges in the next larger square. Both reach from there to spectator
scale, giving four arms from order \(s_j\) to order \(L\).
In each case the corresponding point arms are required. Bounded
ratios can be omitted. Thus
\[
 \mathbb P(A_i)\le C\pi(s)^2\alpha(s,s_i),\qquad
 \mathbb P(B_j)\le C\pi(L)^n\alpha(s_j,L).
\]
For \(j\ge i+3\) the supports are separated (the exterior radius
may decrease by one lattice spacing). Equations \eqref{rad:mix}
and \eqref{rad:relmix} bound the absolute covariance by
\[
 C Q\alpha(s,s_i)\Delta(s_i,s_j)\alpha(s_j,L)
 \le C Q\Delta(s,L)2^{-\delta(i+m-j)}.
\]
For \(j<i+3\) truncate the inner arms at a small multiple of \(s_i\)
and start the outer arms at a large multiple of \(s_i\). The
necessary witnesses then lie in separate buffered annuli and point
boxes. If an annulus has bounded ratio, drop it. Quasi-multiplicativity
bounds both the joint probability and the product by
\(CQ\alpha(s,L)\). The first set of bounds sums geometrically.
The second set costs at most \(C(m+1)^2Q\alpha(s,L)\), which is
\(O(Q\Delta(s,L))\) by \eqref{rad:mix}. This proves the upper bound.

For the lower bound we give the exploration and the geometric
attachment details. A flower has alternating primal and dual boundary
arcs, called petals, in the conventions of
\cite[Definitions~3.1, 3.3 and 3.5]{DM}. The marked endpoints lie on
a reference square. An inner flower has its petals on or outside
that square and the remaining domain contains its interior. The
outer convention is reversed. In a separated double four-petal
flower between scales \(b,2b\), explore from an intermediate square
toward both sides and reveal the region between the two remaining
domains. The two primal petals on one side are connected to their
respective mates by physical paths and separated by the two dual
traversals. The marks on either square have mutual separation at least
half its radius.

We use the following fixed-ratio consequence of the construction in
\cite[proof of Theorem~3.6, (3.11), pp.~28--30]{DM}. Consider a
half-well-separated inner flower at scale \(8mb\) with ordered
coherent wirings. Suppose that two specified primal petals are
in distinct blocks under the lower wiring and in one block under
the upper wiring. For sufficiently large fixed dyadic \(m\), an
increasing decision-tree coupling exposes a separated double
four-petal flower between scales \(b,2b\) with probability at least
\(c(m)>0\). The remaining inner marginals have wirings bracketing the
separate and joined wirings. To see the precise use of (3.11), take
\(\eta=1/m\), \(R=4mb\), the square quad at radius \(R\) with
corner marks, and the centered square of radius \(\eta R\).
Under individually wired petals, the event \(E\) of that construction
links the two matching outer petals by separate physical paths only
to the respective specified original petals. The lower probability
bound also holds when the lower wiring groups other petals. Separation
bounds the number of possible identifications, each of which changes
unnormalized weights by factors in \([1/q,1]\). Explore the flower
and then the exterior of the inner domain in the lower sample as
in the construction. The surviving wirings follow from the separate
links in the lower sample and their presence in the upper sample.
The marginals at each history are the FK laws with the induced
partitions \cite[Proposition~2.6]{DM}. The same estimate appears as
(3.12) on pp.~29--30 of the journal version of \cite{DM}. Its
Lemma~3.4 uses \(\eta>0\).

The plane law itself has probability bounded below of containing
the double flower at any sufficiently large scale \(b\). Apply
the preceding construction in an artificial flower at \(8mb\)
with alternating wired and free sides, and retain only the event
of the explorably matched flower, supported in \(\Lambda_{3b}\).
Buffered comparison in \(\Lambda_{4mb}\) transfers the lower
bound to the plane. In the plane perform the actual exploration
from the intermediate square. In both applications we may require
the marks of the extracted double flower to be at least three
lattice spacings from corners. Otherwise a site within a bounded
distance of a corner has a physical primal arm to order \(b\)
along its petal. The union over these sites has probability \(o(1)\),
uniformly over the starting large flower by buffered comparison.
The test concerns only the exposed paths and marks at the extraction.

In a resulting inner four-petal domain at reference radius \(b\),
two points inside \(\Lambda_{b/2}\) at mutual distance comparable
to \(b\) can attach separately to the specified primal petals
with probability at least \(c\pi(b)^2\) under the separate wiring.
In the outer domain at reference radius comparable to \(b\),
two separated points at radii between \(4b\) and \(Cb\) can
attach separately with probability at least \(c\pi(b)^2\)
by paths external to the inner domain. In both estimates the
two attached components remain physically disconnected within
the explored side. We detail the uniformity in the rough petals.

Make radial staircase cuts from the four marks toward the
square of radius \(3b/4\) in the inner case or out to a square
of radius \(3b\) in the outer case. The inner cuts take their
first step into the strict reference square and the outer cuts
take their first step out, possible by the corner exclusion.
Each sector has a single boundary arc as its far side. Prescribe
a near interval on a flat part of the smooth square a fixed
distance from both cuts. The extremal distance from this interval
to its petal is bounded uniformly. A family of rays over an angular
interval of uniformly positive length connects the two, stopped
at first contact with the petal. The radii stay within fixed
multiples of \(b\). Integrating their lengths and using
Cauchy--Schwarz against any test metric bounds the squared average
length by a constant times the integral of the squared metric.
The rays can be restricted away from the staircases and square
corners uniformly. The same bound holds if near intervals are
extended by short rectangular fingers toward the points and the
near terminals put across the tips. Use the individual petal
arcs before deletion of wired boundary edges, so that each sector
is a discrete quad with a simple boundary.

Require alternating primal and dual hits in the four sectors.
A primal path can stop at the first vertex of its wired side.
For a dual hit use the upper crossing bound on the perpendicular
primal crossing and quad duality. That dual crossing uses no cut
edges on the primal side arcs. The hits remain uniformly probable
conditioned on edges of the opposite color. On shared cuts, fixed
open edges can be accounted for as identifications in the induced
boundary partition, and allowing a fixed closed edge to be
unfixed only lowers the probability of the decreasing dual test.
This gives the crossing bounds from \cite[Theorem~1.2]{DMT}
with arbitrary induced wiring. The target arc for a dual hit uses
the free petal boundary convention of \cite[Definition~3.1]{DM}.

In the smooth region, join the two dual fingers by a crosscut and
run a primal strip from each primal finger to its designated
point on its own side. In the outer region take the dual arc
to cut off one primal finger and its point from the other. These
layouts can be drawn with disjoint polygonal strips of positive
width, keeping the landing intervals fixed. For arbitrary prescribed
positions, move the two target points from convenient positions
along simple polygonal paths avoiding one another, by ambient
homeomorphisms supported in narrow neighborhoods in the smooth
region. Work within a large finite square in the exterior case.
Perturbing the endpoints preserves the clearances. A finite cover
of the compact separated parameter set gives uniform strip widths
and a uniform bound on the number of rectangles needed to cover
them. Use transverse crossings in the overlaps, in particular in
the middle band of every finger, so incoming and continuing paths
meet. Near a point an arm to radius \(2\rho\) meets an open circuit
between \(\rho\) and \(2\rho\) and the strip enters to radius
\(\rho\), with \(\rho\) a small fixed fraction of the scale.
The arm costs at most a constant factor in addition to \(\pi(b)\)
in the lower bound, by buffered comparison. The rectangles and
circuits cost constants by RSW. For each color, condition on the
opposite supports, keeping the smooth buffers disjoint. Positive
association applies to the increasing primal requirements and
to the decreasing dual requirements separately. The uniform
conditional bounds give their joint lower bound by integration.
The dual arc attaches to the two dual petals and separates the
two primal petals on this side. This proves the two attachment
estimates.

We now retain only two spectator spins of opposite charges. Choose
an even radius \(b_0\) comparable to \(16s\), let \(b=8mb_0\),
and choose \(B_0=4^j b\) between \(L/128\) and \(L/32\).
Take \(s/L\) small enough that \(j\ge2\). Start the plane
exploration at scale \(B_0\). On a successful extraction, use
the exterior attachment estimate to attach the spectator marks
separately, and reveal the rest of the exterior. This costs
conditionally at least \(c\pi(L)^2\). The two outer marks attach
to the two surviving petal blocks. The inner domain \(G\) has the
separate coherent wiring \(\xi\), and the spectator neutrality test
is exactly the event \(J\) that the two primal petals join within
\(G\). The test for \(x\) and \(y\) is the event \(A^\xi\) of
their connection counting the indicated boundary identifications.

To transport the lower bound to the original covariance, carry out
this exploration in a large finite free square. For the conditional
expectation martingales of the two increasing indicators
\(1_A,1_B\), the conditional expectation of the product of their
simultaneous increments is the conditional variance of the tested
edge times the two differences of conditional means. The two
differences are nonnegative by comparison. Distinct-time products
have mean zero. At the stop the conditional covariance is
nonnegative by positive association. The original covariance
therefore dominates the expectation of the conditional covariance
over the successful histories described above. The local exploration
probabilities converge to their plane values as the square exhausts
the plane, and the estimates below are uniform over the successful
histories. The connectivities of finitely many marks pass to the
plane limit by absence of an infinite primal cluster.

Let \(\xi'\) join the two primal petals. The boosting coupling
of \cite[Theorems~4.1(i) and 4.8, (4.13)]{DM} from \(B_0\) to
\(b\) succeeds with probability at least \(c\Delta(b,B_0)\).
It leaves a half-well-separated inner flower and induced wirings
bracketing a coherent boosting pair. The observable that counts
boundary identifications is increasing in both the edges and the
partition. On these terminal histories apply the fixed-scale
construction from \(b=8mb_0\) to \(b_0\) to the two petals merged
by the boost. In the resulting inner flower at scale comparable
to \(b_0\), first sample under the separate wiring. The attachment
event has probability at least \(c\pi(b_0)^2\). On it the two
points become connected if one counts the new identification on
the very same edges. Increasing the law to the joined measure can
only increase the joined connection probability. Using the
conditional marginals at each history, and monotonicity on all
other histories, gives
\begin{equation}\label{rad:boostlower}
 \mathbb P_{\xi'}(A^{\xi'})-\mathbb P_\xi(A^\xi)
 \ge c\pi(s)^2\Delta(s,L).
\end{equation}
The ratios used in these comparisons are fixed independently of \(s/L\).

The covariance uses a fixed observable. On
\(A^{\xi'}\setminus A^\xi\) the points have separate primal
traversals to the outer boundary, hence point arms and four
alternating arms up to a small fixed fraction of \(B_0\).
Compare these local witnesses to the plane inside a sufficiently
large buffered square by \cite[Proposition~2.9]{DM}. This gives
\[
 \mathbb P_{\xi'}(A^{\xi'}\setminus A^\xi)
 \le C\pi(s)^2\alpha(s,L).
\]
By \eqref{rad:mix} this error is smaller than half the lower bound
in \eqref{rad:boostlower} for sufficiently small \(s/L\).
For the fixed event \(A^\xi\) the wiring change tilts weights
by \(1\) on \(J\) and by \(1/q\) on its complement, so
\[
 \mathbb P_{\xi'}(A^\xi)-\mathbb P_\xi(A^\xi)
 =\frac{(q-1)\operatorname{Cov}_\xi(1_{A^\xi},1_J)}
        {1+(q-1)\mathbb P_\xi(J)} .
\]
The positive remainder in \eqref{rad:boostlower} therefore
gives the required conditional lower covariance
\(c\pi(s)^2\Delta(s,L)\). The probability of the favorable
exterior histories gives the factor \(c\pi(L)^2\) upon integration.

Finally fix the distinct continuum positions and send the mesh
to zero. The factors \(s/M\) and \(L/M\) tend to \(|x-y|\)
and \(D\). Divide \eqref{rad:neutralidentity} by
\((\sqrt{C_2}\pi(M))^{n+2}\), use the one-arm ratios and
\eqref{rad:thermalmix}, and multiply by \(|x-y|^{2d}\).
The result bounds \eqref{rad:centered}. Only afterward send \(t\)
to zero.
\end{proof}

\section{Radial Hilbert space and the first two fusion thresholds}
\label{rad:disk}

Let \(\mathbb D\) be the open unit disk and \(\Omega\) the empty
word. The action of a disk M\"obius map \(g\) on a word, denoted
by \(T_g\), moves each point and multiplies by the product of
the factors \(|g'|^d\). Put \(\theta z=1/\bar z\). Its action
on words also conjugates coefficients and reverses charges. Use the
form
\[
 \langle X,Y\rangle=S((\theta X)Y).
\]
It is conjugate linear in the first slot. A reflected site at infinity
is evaluated with the chart \(1/z\) there, or by moving the whole
configuration to a finite chart by covariance. In particular a
Cayley map sends this form to the upper half-plane form with
reflection in the real axis.

The latter form is positive. Approximate finitely many upper words
above a lattice row and use their exact reflections below it. In a
finite symmetric free square, conditioning on the spins on the row
makes the two halves independent reflected copies. The Gram form
is the expectation of a squared modulus. This remains true in the
plane limit of the Edwards--Sokal law, obtained by exhausting finite
free squares as in \cite[Section~1, before Theorem~1.1]{T6}, and then in the mesh
limit. To pass the joint spin and bond law to the plane on finite
observables, first require the clusters of their spin sites to be
contained in a larger square and then let that square exhaust the
plane. The error tends to zero by absence of infinite primal
clusters. All point limits in the Gram form concern distinct sites.
Completing the word span modulo the null space gives \(\mathcal H\),
with orthogonal charge sectors and \(\|\Omega\|=1\). Each word
vector is norm continuous in its distinct sites by its reflected
Gram kernel and continuity of point correlations.

For a M\"obius map sending \(\mathbb D\) into itself, covariance
and the chain rule on words give
\begin{equation}\label{rad:adjoint}
 \langle X,T_gY\rangle=\langle T_{g^*}X,Y\rangle,
 \qquad g^*=\theta g^{-1}\theta .
\end{equation}
The map \(g^*\) is a disk self-map because \(g^{-1}\) sends the
exterior into the exterior. Thus every \(T_g\) respects the null
space and every disk automorphism acts unitarily.

Write \(D_r=T_{rz}\) for \(0<r\le1\). For a correlation at
\(n\ge2\) distinct points \(x_i\), every site in a neutral cluster
has an arm to a small fixed fraction of its nearest-neighbor
distance \(\ell_i\). Condition successively outside buffered disjoint
point boxes. Monotonicity, buffered comparison and then the one-arm
ratio give
\[
 |S(X)|\le C_n\prod_{i=1}^n\ell_i^{-d}.
\]
The one-point spins vanish. For fixed words \(X,Y\), put all
reflected points and the origin of the small word in a finite
chart regular at those sites. As \(r\) decreases the inner
distances in \(\langle X,D_rY\rangle\) are comparable to \(r\),
and the outer ones stay bounded away from zero. The dilation
prefactor cancels the bound. Applying this with \(r^2\) shows
\(\|D_rV\|\) is bounded as \(r\downarrow0\) for each finite
linear combination \(V\), since \(D_r\) is symmetric and
\(D_r^2=D_{r^2}\). Moreover
\[
 \|D_rV\|^2\le\|V\|\,\|D_{r^2}V\|.
\]
Iterate and use boundedness along \(r^{2^j}\) to obtain
\(\|D_rV\|\le\|V\|\). Thus these are positive self-adjoint
contractions, strongly continuous including \(r=1\). A strict
disk map, with image closure in the disk, factors as two disk
automorphisms with a concentric dilation between them. To center
its image disk use the automorphism taking its hyperbolic center
to zero. Other disk maps are limits of \(g(rz)\) as \(r\uparrow1\).
The contraction bound, \eqref{rad:adjoint}, and strong continuity
in the map parameters follow by density. The spectral theorem gives
\(D_r=r^L\) for \(L\ge0\) self-adjoint. In fact \(D_{e^{-1}}\)
has trivial kernel by repeated square roots and continuity at one,
and its negative logarithm gives the formula first at rational
times and then at all times. Rotations \(R_\phi=T_{e^{i\phi}z}\)
commute with \(L\). We use \(\Pi_j\) for their Fourier projection
onto \(R_\phi=e^{ij\phi}\).

\subsection{The charged floor and gap}

The one-arm conditional ratio estimate of
\cite[Lemma~A.1, infinite-volume conclusion]{T6}
has the following plane form. If \(B\subset\Lambda_m\) is
nonempty, \(X\ge0\) is an edge function inside \(\Lambda_m\),
and \(T\) is an exterior-measurable union of clusters of the
graph obtained by removing edges induced by \(\Lambda_v\), disjoint from
\(\Lambda_{v-1}\), with \(v-1\ge c_0m\), then
\begin{equation}\label{rad:target}
 \mathbb P(X1_{\{B\leftrightarrow T\}})
 =\bigl(1+O((m/v)^c)\bigr)\vartheta_B(X)
   \mathbb P(B\leftrightarrow T).
\end{equation}
Here \(\mathbb P\) applied to a function denotes expectation.
The law \(\vartheta_B\) is independent of the target. An
inadmissible exterior configuration can have empty target.

Let \(V\) be a single disk word of nonzero charge \(k\), and let \(u_k=\sigma^k(0)\).
Let \(Y,Z\) be exterior words of charge \(-k\) at distances
at least one from the origin. Write \(F(V,Y;r)=S((D_rV)Y)\).
We claim for some \(\eta>0\) that
\begin{equation}\label{rad:crosscharged}
 F(V,Y;r)F(u_k,Z;r)
 =\bigl(1+O(r^\eta)\bigr)F(V,Z;r)F(u_k,Y;r).
\end{equation}
The exponent and the relative error bound can be chosen independently
of the exterior distances.

For the lattice proof use radii \(\ell,m,v,w\) comparable respectively
to \(2rM,r^{2/3}M,r^{1/3}M,M/2\) for mesh \(1/M\).
Both candidate inner words have their marks in \(B=\Lambda_\ell\).
All exterior marks are outside \(\Lambda_w\).
Let \(H\) be global cluster neutrality and let \(X\) test that
every component inside \(\Lambda_m\) missing its boundary has
zero marked charge. This test is increasing and follows from \(H\).
Delete the edges in \(\Lambda_v\) and let \(T\) be the unique
non-neutral exterior cluster if one exists and is unique, and
empty otherwise. Its charge when present is \(-k\). The event
\(J=\{B\leftrightarrow T\}\), evaluated with the full edges for
the connection, is increasing. Once the target is unique, adding
edges can only enlarge it or merge zero-charge clusters.

On \(H\), a non-neutral exterior cluster must touch the omitted
box, since it cannot be a global cluster. An open circuit between
\(v\) and \(w\) joins all such clusters and their charge forces
the connection to an inner mark. Thus \(H\) implies \(XJ\) on
this circuit event. Conversely, on \(XJ\), a circuit between
\(\ell\) and \(m\) joins all inner components escaping their
box and meets the path witnessing \(J\). All unbalanced inner
charge then joins the unique exterior charge of opposite sign.
This gives \(H\). The exceptional circuit absences are decreasing
and cost relative \(O(r^\eta)\) by positive association against
\(H\) or \(XJ\), and dyadic RSW. Using \eqref{rad:target} gives
\[
 \mathbb P(H)=(1+O(r^\eta))\vartheta_B(X)\mathbb P(J).
\]
The first factor depends on the inner word and the second on the
exterior word. Cross-multiply to cancel the factors, including all
spin normalizations. Take the mesh limit at fixed \(r\), proving
\eqref{rad:crosscharged}. Infinite spectator positions follow by
finite approximation in a local chart there with the metric factors
and continuity.

In the reflected form choose \(Z=\theta u_k\).
Since \(D_ru_k=r^du_k\) and \(\|u_k\|=1\), letting \(P_k\)
be the projection onto this vector gives, for each word \(V\)
of charge \(k\),
\[
 0\le\langle(1-P_k)V,D_r(1-P_k)V\rangle\le C_Vr^{d+\eta}.
\]
For any \(b<d+\eta\), the squared mass of its spectral projection
onto \([0,b]\) is at most \(C_Vr^{d+\eta-b}\) and therefore
vanishes. By density and the spectral theorem this proves the gap
and the operator norm bound
\begin{equation}\label{rad:chargedgap}
 \|r^{-d}D_r-P_k\|_{\mathcal H_k\to\mathcal H_k}
 \le r^\eta .
\end{equation}
In particular the overlap of two spins of equal charge with the
opposite origin spin is the three-point value after reflection to
infinity, namely \(K|x-y|^{-d}\). Equation \eqref{rad:chargedgap}
gives this coefficient in their leading charged fusion, with a
power error in norm.

\subsection{The thermal scalar}

Let
\[
 W_0(x,y)=\sigma^+(x)\sigma^-(y)-|x-y|^{-2d}\Omega
\]
and let \(\mathcal K_0\) be the closed span over distinct pairs
in the disk. Centering commutes with M\"obius actions by two-point
covariance, and \eqref{rad:adjoint} shows this span reduces them.
For every pair of nonzero distinct points apply
Proposition~\ref{rad:pairbound} to \(rx,ry\) and the reflected
pair, with the reflected metric factors and the \(r^{2d}\)
dilation factor. This gives
\begin{equation}\label{rad:scalarbounds}
 c_{x,y}r^a\le\langle W_0(x,y),D_rW_0(x,y)\rangle
 \le C_{x,y}r^a
\end{equation}
for sufficiently small \(r\). The upper estimate on this dense
family excludes spectrum below \(a\), by the same projection
argument as for the charged gap. The spectral theorem gives
\(r^{-a}D_r\to E\) strongly on \(\mathcal K_0\), where \(E\)
is the projection onto energy \(a\). The lower estimate gives
\(E\ne0\).

We give the transformation and angular argument for this floor.
For \(g(z)=\beta z/(1-\gamma z)\) fixing zero, put
\(g_r(z)=\beta z/(1-r\gamma z)\). By the chain rule
\(g(rz)=r g_r(z)\), hence for \(v\in E\mathcal K_0\)
\[
 T_gv=r^{-a}D_rT_{g_r}v
 \longrightarrow\ |\beta|^a R_{\arg\beta}v .
\]
Use strong continuity and \(\|r^{-a}D_r\|\le1\) on the reducing
span for this limit. For \(k_{p,b}(z)=p+bz\),
\(k_{p,b}^*(z)=\bar b z/(1-\bar p z)\).
Taking adjoints yields
\begin{equation}\label{rad:scalarproj}
 ET_{k_{p,b}}=|b|^a R_{\arg b}E\quad\text{on }\mathcal K_0 .
\end{equation}
For a unit vector \(v\in E\mathcal K_0\) of rotation weight \(j\),
define \(v(p)=s^{-a}T_{k_{p,s}}v\) for \(0<s<1-|p|\).
This is independent of \(s\) by the dilation relation.
Precompose any disk map \(g\) by a small dilation, then factor
as a small affine disk map based at \(g(0)\) after a map fixing zero.
The fixing-zero relation gives
\[
 T_gv=|g'(0)|^a e^{ij\arg g'(0)}v(g(0)).
\]
In particular \(Ev(p)=v\). Apply \eqref{rad:adjoint} to
\(k_{p,s}^*\circ k_{q,t}\), whose derivative at zero is
\(st/(1-\bar p q)^2\). The resulting kernel is
\begin{equation}\label{rad:weightkernel}
 \langle v(p),v(q)\rangle
 = (1-\bar p q)^{-a-j}(1-p\bar q)^{-a+j}.
\end{equation}
For \(p,q\) on a circle of small radius \(u\), the Fourier
coefficients in degrees \(1\) and \(-1\) are
\((a+j)u^2+O(u^4)\) and \((a-j)u^2+O(u^4)\). Both are
nonnegative by testing this Gram kernel against circle harmonics.
Thus \(|j|\le a\), and all the integer weights at this floor
are zero. The Fourier projections span by circle Fourier
approximation.

Equation \eqref{rad:scalarproj} now shows that
\[
 E W_0(p+bx,p+by)=|b|^{a-2d}E W_0(x,y).
\]
Any two pairs can be sent by respective affine disk maps to the
same pair \((0,t)\), since \(t>0\) can be taken sufficiently
small for both. Their projections are therefore \(|x-y|^{a-2d}\)
times one fixed vector. Write it as \(A\varepsilon\), where
\(A>0\) and \(\|\varepsilon\|=1\). This proves simplicity
at the floor on the pair span and gives the norm limit
\begin{equation}\label{rad:scalarfusion}
 t^{2d-a} W_0(p+tx,p+ty)
 \longrightarrow A|x-y|^{a-2d}\varepsilon(p).
\end{equation}
Here \(\varepsilon(p)=s^{-a}T_{k_{p,s}}\varepsilon\).
For the limit at \(p=0\) use the strong spectral limit. For
general \(p\) apply a fixed affine contraction and cancel its
scalar factors, shrinking fixed shapes by a common factor if
needed. The convergence is uniform on compact separated shapes
and centers in the disk by continuity and uniform contraction
bounds. The overlap normalization is determined by
\[
 A^2=|x-y|^{4d-2a}
 \lim_{r\downarrow0}r^{-a}
 \langle W_0(x,y),D_rW_0(x,y)\rangle .
\]
This limit is a consequence of the spectral projection even
though the lattice estimates only supply comparability.

The scalar obeys
\[
 T_g\varepsilon(p)=|g'(p)|^a\varepsilon(g(p)),\qquad
 \langle\varepsilon(p),\varepsilon(q)\rangle
   =|1-\bar p q|^{-2a}.
\]
The first identity follows by applying the origin transformation
to \(g\circ k_{p,s}\) and the second from \eqref{rad:weightkernel}.
Pairing \eqref{rad:scalarfusion} with exterior words defines
separated correlations with a single scalar, independent of the
separating disk because the limit is taken from the same spin
correlation. Covariance follows from compact uniformity and the exact
M\"obius identity
\(|g(x)-g(y)|^2=|g'(x)g'(y)||x-y|^2\).
After reflection of one vector the scalar two-point kernel is
\(|p-q|^{-2a}\). The overlap with a pair is
\[
 \langle\varepsilon(p),W_0(x,y)\rangle
 = A|x-y|^{a-2d}|(1-\bar p x)(1-\bar p y)|^{-a}.
\]
Indeed apply \eqref{rad:adjoint} with \(k_{p,s}\) and then
project its adjoint action on the pair by \eqref{rad:scalarproj}
and the two-point distance identity. The reflected formula is
\[
 S(\varepsilon(p)\sigma^+(x)\sigma^-(y))
 = A\frac{|x-y|^{a-2d}}{|(p-x)(p-y)|^a}.
\]
The scalar two-point limit allows the two pairs to contract at
independent rates, by norm convergence on both sides of the radial
form.

\subsection{Analyticity in strict disk maps}

The representation is real analytic in operator norm at every
strict disk map. To prove this, consider the real six-dimensional
group of M\"obius maps. Conjugating the dilation \(z\mapsto e^{-t}z\)
by \(z\mapsto(z+p)/(1+\bar p z)\) gives a flow with vector field
\[
 X_p(z)=\frac{p-(1+|p|^2)z+\bar p z^2}{1-|p|^2}.
\]
For positive \(t\) its operator is a unitary conjugate of
\(e^{-tL}\), norm analytic by the bounded holomorphic extension to
\(\operatorname{Re} t>0\). For \(0<c<1\), the fields
\(X_0,X_c,X_{ic}\) span the real space generated by
\(z,1+z^2,i(1-z^2)\). Consider a product with three variable
flows along these fields, followed by a fixed dilation
\(\delta(z)=\lambda z\) with \(\lambda<1\) close to one,
two variable flows along \(X_c,X_{ic}\), a fixed flow
\(\exp(sX_c)\) for small \(s>0\), and a last variable flow
along \(X_{ic}\). At zero variable times the first five
right-translated tangent directions span the complex constant and
quadratic coefficients and the real linear coefficient. Indeed
\(\operatorname{Ad}_\delta\) multiplies constant and quadratic
coefficients by \(\lambda\) and \(\lambda^{-1}\), respectively.
The last direction provides an imaginary linear coefficient for
small positive \(s\). Its first derivative in \(s\) there is
nonzero by the bracket of \(1+z^2\) and \(i(1-z^2)\), whose
linear coefficient is purely imaginary and nonzero. Brackets
with \(z\) only change constant and quadratic coefficients.
Shift all variable times to sufficiently small positive values
preserving full rank. The analytic inverse function theorem and
the product of the norm-analytic positive-time operators give a
norm-analytic neighborhood of a map arbitrarily close to the
identity. For any strict \(g\) choose such a map \(k\) with
\(gk^{-1}\) strict. Multiplication on the left by \(T_{gk^{-1}}\)
transfers analyticity to a neighborhood of \(g\).

In particular, separated spin correlations are jointly real analytic.
Use an affine disk chart about each site, keeping the remaining
sites strictly outside it on a compact parameter box. In that
chart a single spin at \(p\) is \(s^{-d}T_{k_{p,s}}u_k\)
for fixed sufficiently small \(s>0\). Each real coordinate
separately extends holomorphically to a fixed small complex
neighborhood of its interval, uniformly when the others are real.
The bound follows from the operator-valued power series and
the uniformly bounded reflected exterior words. To obtain joint
analyticity, rescale the real coordinate boxes to \([-1,1]^m\)
and substitute a cosine in each coordinate. Shift the integration
contour in the coordinate of largest absolute Fourier frequency.
The Fourier coefficient with index \(\mathbf n\) is bounded by
\(Ce^{-b\max_j|n_j|}\) with \(b>0\). The Fourier series is
jointly holomorphic on a smaller product of strips and agrees with
the original function on real arguments. Local inverse cosines in
the interiors of the boxes finish the proof.

\section{The holomorphic angular pair mode}
\label{rad:angular}

Use the symmetrized pair
\[
 P(x,y)=\tfrac12\bigl(\sigma^+(x)\sigma^-(y)
                  +\sigma^-(x)\sigma^+(y)\bigr),\qquad
 W(x,y)=P(x,y)-|x-y|^{-2d}\Omega .
\]
Its closed span \(\mathcal K\subset\mathcal K_0\) reduces the
disk contractions and has spectral floor \(a\). Set
\(P_2=1_{\{2\}}(L)\Pi_2\) on \(\mathcal K\).
We first prove that \(L\ge2\) on \(\Pi_2\mathcal K\) without
a discrete spectrum assumption.

For a projection \(E_I=1_I(L)\) on a closed interval
\(I=[a,b]\) with \(b<a+1\), use a strict map
\(g(z)=\beta z/(1-\gamma z)\) fixing zero. On \(E_I\) the
identity \(T_gE_I=D_rT_{g_r}D_r^{-1}E_I\) holds with the inverse
restricted to \(I\). Norm analyticity shows that replacing
\(T_{g_r}\) by \(T_{\beta z}\) costs \(O(r^{a+1-b})\),
using \(\|D_r\|\le r^a\) on \(\mathcal K\).
Hence \(T_gE_I=T_{\beta z}E_I\). This is true also at
non-strict maps by approximation in \(\beta\). Taking adjoints,
\[
 E_IT_{k_{p,b'}}=|b'|^L R_{\arg b'}E_I .
\]
Rotation by \(\pi\) fixes \(W(t,-t)\). Every pair is sent to
such a pair by an affine disk map, for suitably small \(t\).
Injectivity of \(|b'|^L\) on the interval and density imply
that the odd weights have no support in \([a,a+1)\).

Now set \(F=1_{[a,2]}(L)\Pi_2\) and repeat the restricted
inverse argument. In the operator Taylor expansion for
\(T_{\beta z/(1-u\gamma z)}\) about \(u=0\), conjugation by
\(R_\phi\) replaces \(u\) by \(ue^{-i\phi}\). Thus the
linear terms in \(u,\bar u\) send weight \(2\) to weights
\(1,3\). Their contribution after the left dilation and right
restricted inverse is \(O(r^{1+(a+1)-2})\). The quadratic
remainder is \(O(r^{2+a-2})\). Both go to zero. Consequently
\[
 T_gF=T_{\beta z}F,\qquad
 FT_{k_{p,b}}=|b|^L e^{2i\arg b}F .
\]
For \(v\) in this range define \(v(p)=T_{k_{p,s}}s^{-L}v\),
with \(0<s<1-|p|\). The inverse here is bounded on the
restricted spectral interval. The definition is independent of
\(s\) and \(Fv(p)=v\). As in the scalar case factor a disk
map after precomposition with a small dilation and use its
fixing-zero action. This gives
\[
 T_g v=\bigl(|g'(0)|^L e^{2i\arg g'(0)}v\bigr)(g(0)).
\]
Let \(\nu_v\) be the scalar spectral measure of \(L\) in \(v\).
Using the adjoint of \(k_{p,s}\) gives the Gram kernel
\[
 \langle v(p),v(q)\rangle
 =\int_{[a,2]} (1-\bar p q)^{-\lambda-2}
               (1-p\bar q)^{-\lambda+2}\,d\nu_v(\lambda).
\]
The radial factors \(s^{-L},t^{-L}\) cancel the factors of
\(st\) from the derivative of \(k_{p,s}^*\circ k_{q,t}\).
The negative first Fourier coefficient on the circle of radius
\(u\) is \(u^2\int(\lambda-2)\,d\nu_v(\lambda)+O(u^4)\),
uniformly for unit vectors, by the compact spectral interval.
It must be nonnegative. Since \(\lambda\le2\), the measure
is supported at \(2\). Thus \(F=P_2\).

It follows that
\begin{equation}\label{rad:Ulimit}
 U=P_2W(1/2,-1/2)
   =\lim_{r\downarrow0}r^{2d-2}\Pi_2W(r/2,-r/2)
\end{equation}
in norm. The projection of an arbitrary pair is
\begin{equation}\label{rad:Uprojection}
 P_2W(x,y)=(x-y)^2|x-y|^{-2d}U.
\end{equation}
Indeed, apply the affine projection identity after moving each
pair to the same sufficiently small centered pair. Thus the range
has dimension at most one. The squared norm \(N=\|U\|^2\) is
also the limit of
\[
 r^{-2}\langle W(1/2,-1/2),D_r\Pi_2 W(1/2,-1/2)\rangle ,
\]
which is nonincreasing as \(r\downarrow0\) by the spectral floor on
weight two. The insertion \(U(p)=s^{-2}T_{k_{p,s}}U\) obeys
\begin{equation}\label{rad:Ucov}
 T_gU(p)=g'(p)^2U(g(p)),\qquad
 \langle U(p),U(q)\rangle=N(1-\bar p q)^{-4}.
\end{equation}
The binomial expansion of this kernel realizes \(U(p)\) as
a norm-convergent power series in \(p\). Pairing with any fixed
exterior word yields a holomorphic insertion. It equals the
physical angular coefficient of the centered pair at
\(p\pm re^{i\phi}/2\) against \(e^{-2i\phi}\,d\phi/(2\pi)\),
times \(r^{2d-2}\) in the limit. This follows by applying a
fixed affine disk contraction to \eqref{rad:Ulimit}. The numerical
limit is independent of the choice of separating disk. For two
opposite-charge spectators, reflection and \eqref{rad:Uprojection}
give
\begin{equation}\label{rad:Utwospin}
 S(U(p)\sigma^+(x)\sigma^-(y))
 =N|x-y|^{-2d}\frac{(x-y)^2}{(p-x)^2(p-y)^2}.
\end{equation}

\subsection{A remote-domain test for nonvanishing}

We spell out the additional joint limits needed for this test.
The full ordered uncolored medial loop ensemble converges with
multiplicities to nested M\"obius invariant whole-plane CLE
\cite[Theorem~1.1(ii)]{OAI}. Macroscopic loops are locally finite
above each positive spherical diameter. The ordered separating
chain about a deterministic point is bi-infinite and tends to
zero and infinity. The point lies on no loop, and winding and
nesting order of matched macroscopic loops are stable in the
loop convergence. For ordinary nested CLE, the conditional law
in the complementary interior components after a generation is
independent nested CLE in each component. We use the whole-plane
restart in the origin component of a stopped large enclosing
loop \cite[Section~2.3, Lemma~2.9]{GMQ}. One may use a
completed surrounding turn of the branch, with the boundary
interpreted by prime ends. Scaling this construction gives a
starting loop whose origin component contains any fixed compact
box with probability tending to one.

By the joint input in Hypothesis~\ref{ward:joint} below, based on
\cite[Theorems~1.2--1.3 and Sections~5--6]{T6},
smeared clock spins, with the same point normalization and the
mesh area factor, converge jointly with the uncolored loops.
Moments of finitely many smooth smearings converge. The joint
law is covariant under a fixed M\"obius coordinate change,
using exponent \(2-d\) for the measure on test sets away from
the pole. In this joint law the field is a mean-square sum of
a common deterministic multiple of loop measures times independent
uniform clock phases on the primal loops. Conditional on the
uncolored ensemble the primal assignment is a fair choice between
the two alternating assignments. Each loop measure is the sum
of the outermost gasket measures in its open interior components.
There is no contribution on the containing trace. The phase
average for a conjugate pair retains exactly the same-loop
measure products, with factor \(1/2\) from the primal
assignment \cite[Theorem~1.3 and Section~6]{T6}.
The gasket measure in an open component transforms under a
conformal bijection \(f\) with exponent \(2-d\), that is,
the mass of \(f(A)\) is the integral of \(|f'|^{2-d}\) over
\(A\) against the original measure
\cite[pp.~1--2 and Theorem~1.2(iii)]{MY}.

Let \(\mathbb H\) be the upper half-plane. About \(b=-20i\)
take concentric closed axis-aligned squares \(Q(l),Q(u)\) of
half sides \(1<l<u<1.2\). Retain loops contained in the
open square ring and winding around \(b\). On success let \(J\)
be the innermost retained loop, and on failure give it a cemetery
value. The test on the lattice is measurable in the bonds of
\(Q(2)\) on sufficiently fine meshes, by tracing the medial
switches up to exit or closure. It has positive limiting
probability. RSW in two strictly interior buffered subrings gives
an open circuit on the inner side and a dual open circuit on the
outer side, with probability bounded below by conditioning on each
other's support. The outer interface of the open circuit cluster
then lies between the two witnesses up to tile errors and winds
around \(b\). The ring excludes small candidates. The radii can
be chosen generically so no candidate attains either threshold
almost surely, by local finiteness of the macroscopic traces.
Stability of winding and order then gives convergence of the
selected loop jointly with the smeared field. Write \(\nu\) for
its subprobability law on success.

The component \(D\) of the sphere minus \(J\) that contains
infinity is simply connected, contains \(\mathbb H\), and has
complement containing \(Q(l)\) and contained in \(Q(u)\).
A round complement disk with these inclusions would have radius
at least \(\sqrt2 l\) and at most \(u\), which is impossible.
Apply \(m(z)=1/(z-b)\). The selection becomes the first
eligible surrounding loop from outside about zero. To justify the
conditional law inside \(m(D)\), use the preceding stopped
enclosing loop, with origin component containing a box strictly
enclosing the transformed ring. On this event the starting loop
and its ancestors cannot qualify. Search the nested generations in
the origin component. Eligibility is determined by the trace,
and therefore at each possible finite stopping generation the
interior component has the ordinary nested CLE kernel conditional
on the revealed information. Every surrounding candidate in that
component occurs at a finite generation. Test the kernel identity
against bounded functions of the selected trace and its interior
first on the good starting event. Enlarging the starting component
makes the complementary probability vanish, yielding the identity
conditional on the selected trace alone.

We next show that for \(\nu\)-almost every \(J\) there is a
bounded linear functional \(B_J\) on the upper-half-plane spin
space such that \(B_J(\Omega)=1\) and the conditional symmetrized
pair moment, off the diagonal, has continuous kernel
\(K_J(x,y)=B_J(P(x,y))\). The norm bound is deterministic.
On the lattice let \(A\) be a bounded continuous function of the
retained loop, vanishing on failure, and \(V\) a linear
combination of spin words above the reflecting row. Denote
antilinear row reflection by \(\Theta\). Conditioning on spins on
the row makes both the spins and the bond randomness in the two
halves independent. Cauchy--Schwarz for the row conditional
expectations, followed by layer cake for \(|A|\) in the two
separated FK boxes, yields
\begin{equation}\label{rad:remote-unif}
 |\mathbb E(AV)|^2\le
 \mathbb E((\Theta V)V)\,\mathbb E((\Theta A)A)
 \le C\mathbb E((\Theta V)V)(\mathbb E|A|)^2 .
\end{equation}
The first bound follows in finite symmetric free squares and
passes to the plane. For the second use \eqref{rad:relmix}
with fixed separated square supports. In the layer-cake bound the
two first absolute moments agree by reflection.

Take \(V\) to be a linear combination of the vacuum and pair
smearings with the two smooth supports disjoint and compact in
\(\mathbb H\). The reflected Gram correlations converge uniformly
on the relevant compact distinct tuples by the point limits along
arbitrary approximations. They converge to the norm of the vector
integral. The left side of \eqref{rad:remote-unif} converges by the
joint field and loop limit and uniform integrability from the fourth
moment bound for smearings. If \(M_J(V)\) denotes the conditional
moment, this gives
\[
 \left|\int A(J)M_J(V)\,d\nu\right|
 \le C^{1/2}\|V\|\int|A|\,d\nu .
\]
By regularity of finite measures on the loop space the inequality
holds for bounded measurable \(A\), giving the almost-sure bound
\(|M_J(V)|\le C^{1/2}\|V\|\). Use a countable rational complex
span containing the vacuum and a countable dense collection of
smooth tests in disjoint rational boxes. On a common full-measure
event this functional descends to the Hilbert quotient and extends
by continuity to the closed pair and vacuum span, with zero
extension on its orthogonal complement. The resulting pair kernel
is continuous away from coincidences by continuity of the word
vectors. The equality with the conditional pair moment on the
countable family determines the off-diagonal conditional measure.

To see the covariance of this conditional measure, work in
\(m(D)\). The phase average and the stopped nested law give a
deterministic constant times the expectation of the following
measure sum. One term is the tensor square of the outermost
gasket measure of \(m(D)\). This term comes from the selected
loop. For each descendant loop include the tensor square of the
sum of its gasket measures over its interior components.
Ancestors contribute no mass in this open component since their
gaskets exclude the interiors of their immediate children on the
chain. The mean-square representation gives this formula on
compact products, first by monotone convergence for the positive
same-loop products on nonnegative tests. It is locally finite on
\(m(\mathbb H)^2\) for almost every selected trace by the
unconditional second moment on a countable compact exhaustion.
A compact subset off the diagonal is covered by finitely many
products of disjoint boxes, so the countable tests identify its
continuous density there.

The measure sum is intrinsic to \(m(D)\). Sample nested CLE
in a reference disk and conformally map it to \(m(D)\).
Open interior components correspond in the prime-end construction.
One can verify the component correspondence by contracting the
reference parametrized trace slightly into the disk and taking
images under the continuous boundary extension of the chart.
The complementary domains of the continuous loop traces have
locally connected boundary. For each fixed interior point off the
trace the winding on the approximating curves agrees under
conformal transport and is stable in the limit. This identifies
the interiors for every interior test. Apply the same procedure
in every subsequent component. Gasket covariance therefore
transports the measure sum with exponent \(2-d\) in each
variable and preserves grouping of the interior components of
each loop.

Undo \(m\) and let \(f:D\to\mathbb D\) be any conformal
bijection. For \(x,y\in\mathbb H\), put
\[
 \rho(x,y)=\frac{|f(x)-f(y)|}{|1-\overline{f(y)}f(x)|},
 \qquad
 R_f(x,y)=\frac{f'(x)f'(y)(x-y)^2}{(f(x)-f(y))^2}.
\]
Two ordered disk pairs at the same pseudohyperbolic separation
are related by a disk automorphism. Transport the conditional
measures in two small product neighborhoods, both initially and
finally in \(\mathbb H\). Applying the Jacobians to the
continuous densities gives the point factor with dimension \(d\)
at each site. In disk coordinates the product of the density
with separation to power \(2d\) is invariant under disk
automorphisms by the M\"obius two-point distance identity.
Consequently, for some scalar function \(F_J\) on realized
separations,
\begin{equation}\label{rad:remote-shape}
 |x-y|^{2d}K_J(x,y)=|R_f(x,y)|^d F_J(\rho(x,y)).
\end{equation}
The same intrinsic conditional measure is used for all these
changes of coordinates.

Choose a center in \(\mathbb H\) at which the Schwarzian of
\(f\) is nonzero. Such a center exists since otherwise
\((f')^{-1/2}\) is locally affine, forcing \(f\) to be
M\"obius by analytic continuation and \(D\) to be round.
Use a Cayley coordinate taking this center to zero and carry
the spin functional by the radial isometry. Continue to denote
the kernel and conformal map by \(K_J,f\). Formula
\eqref{rad:remote-shape} is unchanged by the change of M\"obius
coordinate. The Schwarzian in the new coordinate remains
nonzero at zero.

Write \(w=re^{i\phi}\). The bounded functional and spectral
floor \(a\) give uniformly in direction
\[
 r^{2d}K_J(w/2,-w/2)=1+O(r^a).
\]
The logarithmic derivative in \(r\) of the centered expression
is also \(O(r^a)\). Indeed it is the functional applied to
\(LD_rW(e^{i\phi}/2,-e^{i\phi}/2)\) and
\(\sup_{\lambda\ge a}\lambda r^\lambda=O(r^a)\) as
\(r\downarrow0\). Along the real ray,
\(\rho(r/2,-r/2)=c_0r(1+O(r^2))\) with
\(c_0=|f'(0)|/(1-|f(0)|^2)\), and the quotient by \(r\)
is even and real analytic. Also \(|R_f|=1+O(r^2)\) with
the same logarithmic derivative control on its centered part.
Thus \eqref{rad:remote-shape} and local inversion on the ray give
\(F_J(s)=1+O(s^a)\) and \(sF_J'(s)=O(s^a)\). Symmetry in
the two sites gives the same expansion of \(\rho\) uniformly
in direction. Replacing \(F_J(\rho)\) by \(F_J(c_0r)\)
costs \(O(r^{a+2})\).

In the ratio of \(f'(w/2)f'(-w/2)w^2\) to
\((f(w/2)-f(-w/2))^2\), the coefficient of \(w^2\) is
\(\{f,0\}/6\). Thus
\[
 R_f(w/2,-w/2)=1+\{f,0\}w^2/6+O(r^4),
 \qquad
 \{f,0\}=\frac{f'''(0)}{f'(0)}
          -\frac32\left(\frac{f''(0)}{f'(0)}\right)^2 .
\]
Taking the absolute value to power \(d\), the positive second
harmonic has coefficient \(d\{f,0\}/12\). By
\eqref{rad:Ulimit}, the Fourier projection formula and
boundedness of the functional in the centered chart,
\begin{equation}\label{rad:schwarz}
 B_J(U)=\lim_{r\downarrow0}r^{2d-2}
 \int_0^{2\pi}e^{-2i\phi}K_J(w/2,-w/2)\,\frac{d\phi}{2\pi}
 =\frac d{12}\{f,0\}\ne0 .
\end{equation}
In particular \(N>0\).

\subsection{The double poles against spin words}

Let \(X\) be a word of distinct spin sites. The insertion vanishes
if the total charge is nonzero. For a neutral word it obeys
\begin{equation}\label{rad:doublepole}
 \lim_{p\to x_i}(p-x_i)^2 S(U(p)X)=N S(X)
\end{equation}
at every site \(x_i\). We give the norm control used to test
charged fusion against \(U\).

Translate one site to zero and write \(X=\sigma^k(0)Y\),
where \(Y\) has \(\ell\ge1\) sites \(y_j\) of total charge
\(-k\). Use the insertion disk with center \(p\) and radius
\(s=|p|/2\). The reflected marked spin in disk coordinates is
at \(b=-s/\bar p\), has charge \(-k\), and satisfies
\(|b|=1/2\). The remaining reflected word has sites
\(s/\overline{y_j-p}\) and total charge \(k\).
Let \(V_s\) be this full reflected word without metric factors.
Along any subsequence with \(b\to b_0\), its matrix elements
against fixed disk words satisfy
\[
 s^{(\ell-1)d}V_s
 \ \rightharpoonup\ C_Y\sigma^{-k}(b_0)\sigma^k(0),
 \qquad
 C_Y=S(X)\prod_{j=1}^{\ell}|y_j|^{2d}.
\]
For these matrix elements contract the inner cluster by
\eqref{rad:crosscharged}, calibrating at infinity. The reflected
shapes converge to the distinct points \(1/\bar y_j\).
Its overlap with the conjugate spin at infinity is \(C_Y\)
by inversion, charge reversal and the metric factors. The fixed
spectator at \(b\) stays away from the contracting cluster and
continuity then gives the stated limits on words.

These scaled vectors have bounded norm. To see this, square the
norm and contract the cluster near zero against the other marks
by \eqref{rad:crosscharged}, again calibrating at infinity.
The opposite cluster may move to infinity because the relative
error bound is uniform in the exterior distances. Invert and
apply the same bound to that cluster with its reflected metric
factors. Each replacement costs at most \(Cs^{(1-\ell)d}\),
and after the two replacements the four sites
\(0,b,\theta b,\infty\) are uniformly separated in the sphere.
For \(\ell=1\) the same bound follows by continuity. Thus the
matrix element limits extend by density to the test \(U\).

The physical chart multiplies \(\langle V_s,U\rangle\) by
\[
 s^{-2-(1+\ell)d}|p/s|^{-2d}
 \prod_{j=1}^{\ell}|(y_j-p)/s|^{-2d}.
\]
Combining this factor with the weak limit gives, to order
\(s^{-2}\), the coefficient \(|b_0|^{2d}S(X)\) times
\(\langle\sigma^{-k}(b_0)\sigma^k(0),U\rangle\). The overlap
is \(N\bar b_0^2|b_0|^{-2d}\) by \eqref{rad:Uprojection},
since \(U\) is invariant under charge reversal. Now
\(\bar b=-s/p\). Every convergent subsequence of \(b\)
therefore gives the same limit for \(p^2 S(U(p)X)\), proving
\eqref{rad:doublepole}.

For completeness the physical insertion transforms under a
global M\"obius map as a quadratic differential. Choose
positive affine charts on disks at the insertion and at its
image, keeping the spectators strictly exterior in both charts.
Shrink the first disk so the intervening map is a strict disk
map \(g\). The chain rule sends the reflected image exterior
word to the original one by \(T_{g^*}\), with all spin metric
factors. Equations \eqref{rad:adjoint} and \eqref{rad:Ucov}
give the result in these charts. An inversion about a point off
the sites gives \(S(U(p)X)=O(|p|^{-4})\) at infinity.
Holomorphy and \eqref{rad:doublepole} then give the rational form
\begin{equation}\label{rad:Urational}
 S(U(p)X)=\sum_i
 \left(\frac{N S(X)}{(p-x_i)^2}+\frac{B_i(X)}{p-x_i}\right).
\end{equation}
Here \(B_i(X)\) are the simple residues. Differentiating global
translation, dilation and special conformal covariance of \(S\)
with respect to the holomorphic parameters gives
\[
 \sum_i\partial_{x_i} S=0,qquad
 \sum_i(x_i\partial_{x_i}+h)S=0,qquad
 \sum_i(x_i^2\partial_{x_i}+2h x_i)S=0 .
\]
These derivatives exist by separated real analyticity. They
imply decay to order four at infinity for the expression with
the same double poles and simple residues
\((N/h)\partial_{x_i}S\). The difference has only simple poles,
and multiplication by \(\prod_i(p-x_i)\) gives a polynomial
of degree at most \(n-4\) for \(n\) sites. In particular the
simple residues have this derivative form for at most three
spectators.

\section{A loop calibration for the spin Ward insertion}\label{ward:bound}

We use the radial spin space with an inner product conjugate linear in
the first variable. Write \(S(X)\) for the plane correlation of a spin
word \(X\). The spins have charges \(\pm1\) modulo three, unit
two-point amplitude, dimension \(d=2/15\), and holomorphic weight
\(h=d/2=1/15\). The scalar threshold is \(a=4/5\). In this section
we construct a vector \(t\) of radial weight two with
\(\|t\|^2\le 2/5\). Its insertion in an isolating disk realizes
the single-stress Ward identity for exterior spins.

\subsection{Loop and spin inputs}\label{ward:inputs}

\begin{hypothesis}[Plane convergence and geometry]\label{ward:geometry}
The critical square-lattice FK(3) medial ensemble converges on the
sphere to nested whole-plane \(\mathrm{CLE}_{24/5}\), retaining
multiplicities and cyclic traversal up to reversal. The collections are
locally finite above every positive spherical diameter. Winding about
fixed points off the limiting trace is stable for the matched
macroscopic curves, and a deterministic point lies on no loop almost
surely. We use the surrounding-loop topology of \cite[Section~2, Lemma~2.1]{T6} and
\cite[Appendix~A, Lemmas~A.1--A.3]{Mix}. In particular each trace has open components
of different winding class and interiors are ordered by nesting.
Unrelated loops have disjoint interiors, and an ancestor's gasket
misses the open interior of a child. In a simply connected complementary
component the chart from the disk extends continuously to its
boundary. For distinct ambient loops the descendant relation is
strict inclusion of winding interiors. Indeed a descendant has a trace
point off the ancestor in its interior, outside the descendant's own
open interior. Incomparable loops have disjoint interiors.
\end{hypothesis}

The convergence input is \cite[Theorem~1.1(ii)]{OAI}. We use the
critical circuit lower bounds with uniform boundary conditions and
the following polynomial relative mixing estimate in the full-plane
lattice law. For nonnegative observables \(Y,Z\) supported in a box
of radius \(K\) and outside a concentric box of radius \(L\),
respectively, for \(L/K\) sufficiently large,
\[
 \big|\mathbf E[YZ]-\mathbf E[Y]\mathbf E[Z]\big|
 \le C(K/L)^\delta\,\mathbf E[Y]\mathbf E[Z]
 \qquad(\delta>0).
\]
The constants are uniform in the mesh in the separated windows used
below. This is the event estimate of \cite[Theorem~5 and the
following display, p.~11]{DST}, extended by layer cake. A bounded
box has all-order moment bounds for the number of complete traces
contained in it above any fixed positive diameter cutoff. Indeed
one can cover the box by finitely many smaller squares and surround
each with a fixed-aspect annulus, with outer diameter less than the
cutoff. Every such trace crosses one of the annuli. The annular
loop-count bound \cite[Lemma~A.1 and Corollary~A.2]{Tail}, used with slack at the
annulus boundaries, yields the moment bounds and their passage to
the plane limit.

\begin{hypothesis}[Joint field and component gaskets]\label{ward:joint}
The unit-normalized lattice spins smeared against finitely many
compact smooth tests converge jointly with the uncolored traced
ensemble to a random distribution \(\Phi\) and the plane CLE.
The smearings have uniformly bounded moments of every order. The
joint law is Möbius covariant for tests away from poles, with scalar
dimension \(d\), and invariant under line reflection. Given the
uncolored loops, one fair coin chooses between the two alternating
assignments of primal loops. Conditional on this choice, each primal
loop carries an independent uniform cube root of unity. Its
coefficient is a common deterministic multiple of the sum, over
its open interior components, of the root CLE gasket measure in
each component. There is no mass on the containing loop. The
phase sum converges in mean square on smooth compact tests. Under
a conformal bijection \(b\) between open components the gasket
measure \(\mu\) is transported according to
\[
 \mu_{b(V)}(b(E))=\int_E |b'(z)|^{2-d}\,d\mu_V(z),
 \qquad E\subset V.
\]
For the conjugate charge we conjugate the phases.
\end{hypothesis}

The joint input uses \cite[Theorems~1.2--1.3, Sections~5--6]{T6}. Joint convergence of the loop variables and
finitely many spin proxies is provided by \cite[proof of Lemma~5.1]{T6}. In the two proxy replacements in
\cite[Lemma~5.2 and (8)]{T6}, a bounded Lipschitz test can retain the
ensemble as an unchanged coordinate. The mean-square replacement
errors still apply. The all-order bounds in \cite[proof of Theorem~1.2, pp.~13--14]{T6}
give moment convergence by H\"older. For the joint covariance in
\cite[Section~5, proof of Theorem~1.2]{T6}, the cluster bijection in
\cite[Proposition~2.2]{T6} reindexes clusters along the
chain at the pole. The two proper colorings are permuted and the
independent labels are relabeled. The original ensemble is
recoverable from the transported one, so this preserves conditional
fairness and independence. The transformed proxy limits give the
joint covariance on this coupling. The component measure and common
normalization are the content of the gasket input from
\cite[Theorem~1.3, Section~4 before Lemma~4.2, and Section~6]{T6}.
For the covariance of the open-component gasket measure, use
\cite[pp.~1--2, (1.1), and Theorem~1.2(iii)]{MY}. The local content
description gives the transformation on compacts by subdivision
where \(|b'|\) varies by an arbitrarily small factor.

\begin{hypothesis}[Counting disintegration]\label{ward:palm}
For the whole-plane uncolored nested ensemble, mark one original
traced loop by summing over all loops with multiplicity. Given this
marked trace under the resulting counting measure, the remaining
collections in its complementary components are independent
ordinary nested CLEs with parameter \(24/5\), with the
boundary-touching convention. In a simply connected component the
ordinary nested law is the image of the disk law in intrinsic
conformal coordinates.
\end{hypothesis}

This is \cite[Proposition~7.3, \S7.2, p.~51]{ACSW} in the regime
\(4<\kappa'<8\). We use the marginal in one component. The
conditioning is for a geometric mark under counting. Restricting
or weighting the mark by a function of its trace alone preserves
this conditional law.

\subsection{An angular test on outer boundaries}\label{ward:calibrate}

For an original trace let \(\gamma\) be the boundary of its
unbounded complementary component in the displayed plane chart.
We count these boundaries with the multiplicity of the original
traces and denote their intensity by \(\nu\).
By \cite[Theorems~1.1 and~1.2]{ACSW}, \(\nu\) is a positive
multiple of the SLE loop measure at
\(\kappa=16/(24/5)=10/3\). In particular its curves are Jordan.
We use the intensity statement for individual outer boundaries.

For a boundary separating zero and infinity denote the interior
conformal radius by \(\rho\) and the logarithmic capacity by
\(R\). Write the exterior uniformization and its slope-one
inverse as
\[
 H(\zeta)=R\zeta+A+B/\zeta+\cdots,\qquad
 m(z)=RH^{-1}(z)=z-A+k/z+\cdots,\qquad k=-RB.
\]
Write the interior chart as
\(\rho z(1+\sum_{j\ge1}a_jz^j)\). Our tests are finite linear
combinations of
\[
 F(\gamma)=\chi(\log\rho)\psi(\log(\rho/R))P(a,\bar a),
 \qquad \chi,\psi\in C_c^\infty(\mathbb R),
\]
where \(P\) is a polynomial in finitely many coefficients. Extend
the tests by zero on curves that do not surround zero. These are
the tests of \cite[(1.9), (1.26) and (2.6)]{BJ}. Their support
satisfies \(0<\delta_0<\rho,R<C_0\). The interior Koebe theorem
gives a ball about zero in the filling, and the exterior Koebe
theorem gives a uniform bound on its diameter. Thus the boundary
lies in a fixed annulus and the entire original trace lies in a
fixed disk. The intensity of each such window is finite by
\cite[(1.11)]{BJ}.

There is a test \(F\) of rotation character \(-2\) such that
\(F(\bar\gamma)=\overline{F(\gamma)}\) and
\begin{equation}\label{ward:calibration}
 M=\int Fk\,d\nu>0,qquad
 \int D\,d\nu=\frac{c_*}{2}M,qquad c_*=4/5,
 \qquad
 D(\gamma)=\left.\partial_u\right|_0F((z+uz^3)\gamma).
\end{equation}
All complex derivatives in such variations are Wirtinger
derivatives. To obtain a nonzero pairing, first observe that \(k\)
cannot vanish almost everywhere. Choose a positive-mass window of
surrounding curves in an annulus \(a_0<|z|<b_0\), using
\cite[(1.11)]{BJ} and exhaustion. For \(0<|u|<a_0^2\), the map
\(z\mapsto z+u/z\) is univalent on this annulus and the exterior
of every curve there. Its image curve surrounds zero by winding
along the homotopy with \(u\) replaced by \(su\), \(0\le s\le1\).
Composition with \(H\) changes the exterior coefficient from
\(k\) to \(k-u\). By \cite[Theorem~5.1, (5.2)]{Zhan} the
domain loop measures on the two annuli are conformally transported
and locally equivalent to the plane measure on traces compactly
contained in them. The equivalence follows from the strictly
positive finite domain density. A nonzero shift of an almost
surely zero coefficient contradicts this equivalence.

The area theorem gives \(|k|\le R^2\). Cut off \(k\) with
nonnegative plateaus in the two window coordinates so the result
is nonzero in \(L^2(\nu)\). Use the density in
\cite[Lemma~2.5 and its proof]{BJ} to approximate its conjugate
and multiply by the plateaus again. Projection to rotation
character \(-2\) preserves the test class by the monomial rotation
law. It preserves the pairing with \(k\), which has character
two. Multiply by a phase to make the pairing positive, then
average with the conjugate reflection of the test. Reflection
invariance of the intensity gives the asserted symmetry and the
same pairing.

For the second identity of \eqref{ward:calibration}, apply the
conformal derivative and integration-by-parts formulas of
\cite[Definition~2.6, Proposition~2.8, and Theorem~4.1,
(4.1)]{BJ} with \(v=z^3\partial_z\). Use a real plateau
identically one on a neighborhood of the support windows as the
second test. Its derivative vanishes there. In the bilinear
identity the remaining multiplier is
\(c_*(\vartheta(v)-\widetilde\vartheta(v))/12\), with
\(c_*=1-6(2/\sqrt\kappa-\sqrt\kappa/2)^2=4/5\).
This sign uses the \(u\) coefficient in \cite[(4.10)--(4.11),
proof on pp.~44--45 and compact test identity on p.~48]{BJ}.
The interior residue in \cite[(1.14)]{BJ} vanishes. The
exterior pairing extracts the \(z^{-1}\) coefficient of
\(z^3\mathcal S m(z)\), where \(\mathcal S\) denotes the
Schwarzian. Since \(\mathcal S m(z)=-6kz^{-4}+O(z^{-5})\),
the exterior residue is \(-6k\). This gives \eqref{ward:calibration}
with the same intensity normalization on both sides.

\subsection{Local coordinate changes}\label{ward:coordinates}

Set \(Q_s(z)=z/(1-sz)\) and
\(J(\gamma)=\tfrac12\partial_s^2|_0 F(Q_s\gamma)\).
For small \(s\), preimages of all contributing curves lie in a
fixed enlarged window. Möbius invariance of the plane intensity
\cite[Theorem~4.2(ii)]{Zhan} gives
\(\int F(Q_s\gamma)\,d\nu=\int F\,d\nu\).
The uniform bounds below justify differentiation, and hence
\(\int J\,d\nu=0\).

Suppose \(h_t\) fixes zero with derivative one, is holomorphic
on a disk strictly larger than the window, and has the expansion
\[
 h_t(z)=z+b t z^2+e t^2z^3+O(|t|^3)
\]
in \(C^1\), with bounded \(b,e\) and uniform remainder.
The \(t^2\) coefficient in the expansion in \(t,\bar t\) of
\(F(h_t\gamma)\) is
\begin{equation}\label{ward:jet}
 b^2J(\gamma)+(e-b^2)D(\gamma).
\end{equation}
All coefficients are bounded on the window, and the remainder
after degree two is \(o(|t|^2)\) uniformly. The functions
\(D,J\) are uniformly continuous under conformal changes
tending to the identity in \(C^1\) on a larger disk.

Here are the capacity estimates needed for these assertions. The
interior coefficients transform by composition of the interior
chart. For \(Q_s\) the transformed capacity is
\[
 R_s=\frac{R|m'(1/s)|}{|s|^2(|m(1/s)|^2-R^2)}.
\]
Indeed \(R/m\) charts the original exterior to the unit disk.
Send its value at \(1/s\) to zero by a disk automorphism, and
use \(z=1/(s+w)\) near the new infinity, at \(w=0\).
The expansion of the displayed expression through \(s=0\)
has uniform real-analytic bounds by the area theorem and the
uniform capacity and center bounds. The center \(A\) is the
mean of \(H\) on the unit circle and is bounded by the
outer radius of the window.

For \(z\mapsto z+uz^3\) the first variation of \(\log R\) is
\begin{equation}\label{ward:capacity}
 \Re\{u(3A^2+4RB)\}+o(|u|).
\end{equation}
To see this, maximize log-distance energy over probability
measures on the curve. Under the map the energy of a finite-energy
probability \(\lambda\) changes by
\[
 \Re\{u[2\lambda(z^2)+\lambda(z)^2]\}+O(|u|^2),
\]
uniformly by expanding the ratio of pairwise distances.
The original maximizing probability is harmonic measure from
infinity, the pushforward by \(H\) of uniform angle, with
moments \(A,A^2+2RB\). Use this probability for a lower bound,
and pull back the perturbed maximizing probability for the upper
bound. To see that the moment difference in these bounds tends
to zero uniformly, take any sequence of curves in the window
and perturbations tending to the identity. After passing to a
subsequence the original and perturbed compact traces converge
in Hausdorff distance to the same continuum. Their exterior
domains then have the same Carath\'eodory kernel at infinity.
Compacts in the unbounded component of the complement of the
limit, joined to infinity there by a compact corridor on the
sphere, eventually stay exterior. Every neighborhood of a
point on the limiting trace meets the traces eventually, which
gives the converse kernel inclusion. Capacity stays bounded above
and away from zero, by comparison of log-distance energies
under the bi-Lipschitz perturbations. The exterior charts
therefore have the same limiting coefficients. The first two
moments in the bounds have the same limit, since pulling back
moves every point by \(o(1)\). This proves \eqref{ward:capacity}
with a uniform error. The same compactness argument shows the
uniform variation of the exterior coefficients under the
near-identity changes in the assertion.

Maps differing by \(O(|t|^3)\) in \(C^1\) on the disk have
capacities differing by \(O(|t|^3)\) in logarithmic scale, by
comparison of their pairwise distance ratios. Factor \(h_t\),
up to this error, as
\[
 \big(z+(e-b^2)t^2 z^3\big)\circ Q_{bt}.
\]
Combining the interior composition rules, the uniform analytic
Möbius expansion and \eqref{ward:capacity} proves
\eqref{ward:jet}. The first cubic variation only has to be
continuous under the intervening Möbius map. The formula for
the Möbius expansion and the moment formulas give the asserted
continuity of \(J,D\) under near-identity changes, using also
the composition rule for the finitely many interior coefficients.
For a curve moved into support by a local map, its preimage in
the inverse branch on the larger disk lies in an enlarged
window. Winding is preserved, and bounds on diameter and
distance from zero give capacity and conformal radius bounds
by distortion and Koebe. Thus the expansions apply also to the
tests extended by zero.

A conformal embedding on a disk strictly larger than the trace
and its filling carries the filled hull and its outer boundary
to those of the image trace in the new coordinate. Indeed its
image carries the exterior collar and the components reaching
that collar. This observation will allow coordinate transport
of tests selected through the complete original trace.

\subsection{The large-disk loop limit}\label{ward:diskloops}

Let \(G=D\) or \(G=J\). For ordinary nested CLE in \(L\mathbb D\)
we claim that
\begin{equation}\label{ward:disklimit}
 \mathbf E_{L\mathbb D}\sum_\gamma G(\gamma)
 \longrightarrow \int G\,d\nu
 \quad (L\to\infty).
\end{equation}
We also prove uniform first-moment bounds for counts in any
fixed window with \(\rho,R\) bounded above and away from zero.
Such tests are Borel functions of the complete raw traces in
a fixed ball with diameters bounded below. For example the
unbounded component is recognized by connectivity to an
exterior annulus through chains of rational balls avoiding the
trace, and then taking closures determines its boundary. The
maps of the Jordan boundaries are Borel by
\cite[Appendix~B, Lemma~B.1]{BJ}.

For \(0<\eta<1/10\), let \(V_L\) count the original plane
traces that wind about zero and are confined to the ring
\((1-\eta)L<|z|<(1+\eta)L\). Its mean is positive. In two
disjoint subannuli with slack, an inner primal circuit and
an outer dual circuit force a surrounding interface between
them. The events are obtained by chaining bounded-aspect
crossings in each subannulus, with the uniform boundary
condition estimates allowing conditioning between them.
Convergence and winding stability give a positive limiting
probability. The mean is finite by the intensity bound since
the filling contains the inner disk and is contained in the
outer disk. All moments exist by the annular count bound, and
the law of \(V_L\) is independent of \(L\) by scale invariance.

For every nonnegative measurable test \(Y\) of the central
raw trace collection in a fixed box and above a positive
diameter threshold, the relative mixing estimate gives, for
large \(L\),
\begin{equation}\label{ward:ringmix}
 \left|\frac{\mathbf E[V_LY]}{\mathbf E V_L}
             -\mathbf E Y\right|
 \le C L^{-\delta}\mathbf E Y
 \qquad(\mathbf E Y<\infty).
\end{equation}
To transfer the estimate to these observables, take generic
cutoffs for the diameters and radial extrema within the two
separated regions, allowing room at the support margins.
Complete lattice traces confined to a region are detectable
by local edge switches, with a mesh buffer, by following each
trace until completion or exit. At generic cutoffs this
restriction is continuous almost surely in the matched
macroscopic collection topology. The winding condition is
stable by Hypothesis~\ref{ward:geometry}. Joint convergence
thus transfers both product inequalities to bounded continuous
nonnegative functions of the two restricted collections.
Regularity of the joint and marginal measures extends the
inequalities to bounded measurable functions of the
restrictions. Monotone convergence allows the count \(V_L\)
and integrable \(Y\). For signed or complex tests the same
two inequalities bound integration against the difference
measure by \(CL^{-\delta}\mathbf E|Y|\). The separation
constants are independent of small \(\eta\). We may take
\(\eta\) through generic values for the two radial boundaries.

Under the probability formed by counting one of these
\(V_L\) traces and normalizing by \(\mathbf E V_L\), let
\(V\) be its component containing zero. Then
\[
 (1-\eta)L\mathbb D\subset V\subset(1+\eta)L\mathbb D.
\]
Hypothesis~\ref{ward:palm} gives ordinary nested CLE in
\(V\), which contains the central trace window for large
\(L\). This also shows that compactly interior ordinary disk
traces have Jordan outer boundaries almost surely. Apply a
chart from such a bounded central component to the disk,
restrict to traces compactly contained there and use the
whole-plane Jordan property and the coordinate transport of
hulls. A countable compact exhaustion gives the assertion
on all compactly interior traces.

Let \(b_V:L\mathbb D\to V\) fix zero with positive derivative.
The derivative is between \(1-\eta\) and \(1+\eta\) by
monotonicity of conformal radius. The normalized univalent
map bounds give \(b_V(z)=z+O(\eta+L^{-1})\) in \(C^1\)
on each fixed central compact, with the same bound for the
inverse there. Indeed after normalizing the domain to the
unit disk the first derivative gives the linear term and
the higher terms on the central compact are bounded by
univalent distortion. Enlarging the window by fixed factors
includes images and preimages for all sufficiently small
\(\eta\) and large \(L\).

Apply \eqref{ward:ringmix} first to the plane count in an
enlarged window. Its mean is finite. Every disk loop in the
prescribed window maps to a counted loop in the enlarged window
for every marked ring trace, so this proves the uniform
first-moment bound for the disk. Apply the same estimate to
\(Y=\sum_\gamma G(\gamma)\) and compare the conditional
expectation with that in the radius-\(L\) disk by transport
through \(b_V\). The test discrepancy in absolute mean is
bounded by a quantity tending to zero as \(\eta+L^{-1}\to0\),
by the uniform continuity of \(G\) and the uniform enlarged
count bound. Take \(L\to\infty\) and then \(\eta\downarrow0\)
to obtain \eqref{ward:disklimit}.

\subsection{The mean and reflected square of the detector}

In a simply connected domain with a conformal chart to the unit
disk satisfying
\[
 g(p+u)=\alpha(u+b u^2+e u^3+O(u^4)),\qquad \alpha=g'(p)\ne0,
\]
let \(A_s(p)=\sum_\gamma F((\gamma-p)/s)\). Eligible
complete traces lie in a disk of radius \(Cs\) about \(p\),
so the coordinate change can be made on a larger disk. In
the image disk divide by \(\alpha s\). The rescaled disk
ensemble has the rotation-invariant law in the disk of radius
\(1/(|\alpha|s)\). Its curves are tested through the local
inverse
\[
 u\longmapsto\frac{g^{-1}(\alpha s u)-p}{s}
   =u-b s u^2+(2b^2-e)s^2u^3+O(s^3),
\]
uniformly with first derivatives on the detector disk. To
average over angle, rotate the disk curves by \(e^{i\theta}\)
and pull this scalar rotation outside the inverse chart.
This multiplies the value of \(F\) by \(e^{-2i\theta}\)
and puts \(t=s e^{i\theta}\) in the local Taylor jet.
The constant, linear, mixed quadratic and antiholomorphic
quadratic terms all integrate to zero. By \eqref{ward:jet},
\eqref{ward:disklimit} and the uniform count bound,
\begin{align}
 s^{-2}\mathbf E A_s(p)
   &=b^2\int J\,d\nu+(b^2-e)\int D\,d\nu+o(1)
     \notag\\
   &=-\frac{c_*}{12} M\mathcal S g(p)+o(1).
   \label{ward:mean}
\end{align}
The error is uniform over families with a fixed local chart
disk, common bounds on the normalized jets and their
remainders, and bounded \(|\alpha|\). The disk limit is used
after extracting the quadratic term, so plain convergence
in \eqref{ward:disklimit} suffices.

Set \(A_r=A_r(0)\) in the full plane and let \(\Theta\)
be antilinear radial reflection. In the holomorphic reciprocal
coordinate \(y=1/z\), the observable \(\Theta A_s\) takes
the same detector test at scale \(s\). The physical spatial
reflection is \(1/\bar z\) and the test has the real symmetry
in \eqref{ward:calibration}. For this observable take outer
boundaries in the reciprocal chart after changing coordinates.

To compute the pairing, count a trace of \(A_r\) with
outer boundary \(r\gamma\). Under
Hypothesis~\ref{ward:palm}, its exterior collection is ordinary
nested CLE in the exterior component. For \(rs\) small, the
entire trace of every contributing reflected detector lies
in that component. The exterior uniformizer in the reciprocal
coordinate is
\[
 g(y)=\frac{R}{m(1/(ry))}
     =Rry\big(1+A ry+(A^2-k)r^2y^2+O((ry)^3)\big).
\]
In the coordinate \(w=ry\) the domain contains a fixed disk
about zero and the detector has scale \(rs\). The Schwarzian
of the uniformizer there is \(-6k\) at zero, and Laurent
bounds give the uniform jet estimates used in
\eqref{ward:mean}. The trace window is bounded, and scaling
invariance gives the same boundary intensity \(\nu\) at
every \(r\). Thus disintegration and \eqref{ward:mean}
give
\begin{align}
 \frac{\mathbf E[(\Theta A_s) A_r]}{(rs)^2}
   &=\int F(\gamma)
      \left(\frac{c_*}{2}M k(\gamma)+o(1)\right)d\nu(\gamma)
     \notag\\
   &\longrightarrow \frac{c_*}{2}M^2
   \qquad(rs\downarrow0).
   \label{ward:twoloop}
\end{align}
The error is uniform on the finite-intensity window. In
particular, for \(B_r=-A_r/(Mr^2)\) its reflected square
converges to \(c_*/2=2/5\).

\subsection{Reflection and the spin law in an observed component}

For a finite linear combination \(X\) of smooth spin words
supported in the disk, choose the compact supports disjoint
within each word. Initially let them avoid zero. We have
\begin{equation}\label{ward:reflection}
 |\mathbf E[(\Theta B_r)X]|^2
 \le \mathbf E[(\Theta B_r)B_r]\,
       \mathbf E[(\Theta X)X],
 \qquad Cr<1.
\end{equation}
First take bounded continuous functions of the finite
collection of raw traces confined to a slightly larger disk,
above a smaller positive diameter cutoff. The boundaries and
cutoffs can be taken generic so that the continuum
restrictions put no trace at equality almost surely. Under
a Cayley map to the half-plane the window and the spin
supports remain in compact sets. At lattice mesh the
restricted complete traces are determined by switches in
that half-plane, up to a mesh buffer, and their reflections
are determined by reflected switches. In a symmetric free
square, the two spin-bond halves are conditionally independent
and reflected copies given the spins and the horizontal
bonds on the row of reflection. The Edwards--Sokal bond law
is the product law on like-spin edges conditional on the
spins. Factorization therefore gives the conditional squared
absolute mean of any linear combination of these observables.
Pass first to the free infinite-volume limit, as in
Section~\ref{rad:disk}, and then to the mesh limit. Joint convergence
and the spin moment bounds pass the matrix entries, and
joint Möbius covariance transports the reflection to the
circle with the spin metric factors. Finally approximate the
Borel functional \(B_r\) by bounded continuous functions
in ordinary \(L^2\) on this finite collection space. The
fixed-radius count bound proves square integrability.
Reflection preserves the ordinary \(L^2\) norm, so ordinary
Cauchy--Schwarz passes each entry of the reflection matrix
to the limit and proves \eqref{ward:reflection}. This
argument only takes lattice limits of observables of raw
traces in the bounded-continuous approximation.

We next describe the spin law in an observed component of
a counted raw trace. The observation supports lie strictly
inside that open component. If the component is exterior
in the observation chart, choose a pole in a different
winding class of the marked trace, which exists by
Hypothesis~\ref{ward:geometry}. The difference-of-winding
formula then makes the observation component an interior
component for the new chart. For a measure-theoretic
implementation, partition the marks according to the first
rational pole in the other class. Each piece uses a fixed
Möbius map, and the indicator of the piece depends only on
the selected trace. Apply joint covariance to the sum over
all marks with this weight, using nonnegative weights first.
Under the fixed map the geometric mark is the transported
original trace. The relabeling of the spin clusters is the
one in Hypothesis~\ref{ward:joint}; the geometric mark
therefore does not carry a predetermined primal label.
Counting disintegration in the transformed ensemble
supplies ordinary nested CLE in the observation component.
The weight still depends on the marked trace alone.

In that interior component the marked loop contributes
its component gasket if it is primal. Ancestor gaskets
miss the observation component because it lies in the
open interior of the child on the ancestral path. Unrelated
loops and descendants in other components have no interior
there. These are the nesting statements in
Hypothesis~\ref{ward:geometry}. Each descendant contributes
its own component measures with one phase after summing all
its contributions. Exactly one common fair parity is used
for the root and all descendants.

To transport this description by an intrinsic chart
\(b:\mathbb D\to V\), let \(A_0\) be a descendant
trace in the closed disk and \(w\in\mathbb D\setminus A_0\).
The continuous extension and injectivity in the open disk
imply
\[
 \operatorname{ind}(bA_0,b(w))=\operatorname{ind}(A_0,w).
\]
Indeed the ratio \((b(z)-b(w))/(z-w)\) extends across
\(w\) and is continuous and nonvanishing on the closed
disk. It therefore has zero winding along \(A_0\). For a
point outside \(\overline V\), contraction of \(A_0\) in
the closed disk followed by \(b\) shows that the image
loop has zero winding there. This is also true at any boundary
point off the mapped trace. Radial contraction of the disk loop
avoids all preimages of that point initially, and at positive
times lies inside the open disk. By the index identity the complete
winding interiors thus correspond under the open chart. Their
strict containments determine nesting and relative parities even
when boundary prime ends are identified. See also
\cite[Section~4, before Lemma~4.2]{T6}. Use gasket covariance in
each open component, with no mass on pinched boundaries.
This transports the spin description back to the observation
chart. In particular, for an exterior observation component
its conditional moments depend on the marked trace through
the outer boundary in the detector chart. This justifies
pushing the mark forward to \(\nu\) after calculating its
conditional spin expectation.

We record the integrability for this procedure. For a
nonnegative smooth envelope \(\chi\) of the absolute test
functions let \(Q\) be the sum of squares of the primal
loop masses tested on \(\chi\), with the normalization
included. Orthogonality of independent phases identifies
\(Q\) with the conditional second absolute moment of
\(\Phi(\chi)\) given the loops and parity. Jensen gives
\[
 \mathbf E Q^n\le\mathbf E|\Phi(\chi)|^{2n}
 \quad(n\ge 1).
\]
For a finite tail of the phase sum the conditional moment
of order \(2n\) is bounded by a constant times the
\(n\)-th power of its tail sum of squares. In the expansion
of the moment every surviving block has at least two
factors, and each higher sequence norm of its masses is
bounded by the square norm. The bounds give convergence
of products also after applying counting weights, by
Hölder and the all-order count bounds. For nonnegative
tests the charge-word expectation is a positive measure.
The phase average keeps precisely the terms whose charge
sum vanishes on each chosen primal loop, and the resulting
series is monotone under truncation. The parity average is
taken once for the entire word. Thus intrinsic disk
correlation measures may be defined by the positive
series and transported by the preceding charts before
their local finiteness is established. The bounds also
justify splitting a complex trace weight into signed real
and imaginary parts.

\subsection{The large-disk spin limit}\label{ward:diskspin}

For fixed charges let \(\mu_L\) be the intrinsic correlation
measure in the disk of radius \(L\), including the root
gasket and the common parity in the preceding description.
On compact products of separated spin sets, these measures
have uniformly bounded mass as \(L\to\infty\) and converge
on compact smooth tests to the plane correlations. We give
the limiting argument using mixing for raw loops.

Use the remote ring count \(V_L\) from
\eqref{ward:ringmix}, with fixed relative thickness
\(\eta>0\). For every fixed \(L^2\) spin observable \(X\),
\begin{equation}\label{ward:spinring}
 \frac{\mathbf E[V_LX]}{\mathbf E V_L}
 \longrightarrow \mathbf E X .
\end{equation}
To prove this, condition \(X\) on the full uncolored
ensemble and approximate that conditional expectation in
\(L^2\) by bounded functions of the complete raw traces
in increasing finite boxes above decreasing positive
diameter cutoffs. These restrictions generate the ensemble
since each individual plane loop is bounded almost surely.
For each approximant use \eqref{ward:ringmix}.
Cauchy--Schwarz bounds the normalized error due to
approximation by its \(L^2\) norm times
\(\|V_L\|_2/\mathbf E V_L\), which is independent of \(L\)
at fixed \(\eta\). This proves \eqref{ward:spinring} in
particular for all compactly smeared words.

Under counting a ring trace, map the radius-\(L\) disk
to its observation component \(V\) by \(b_V\) as before.
The conditional spin law is \(\mu_L\) with the tests
pulled back through \(b_V\), so a single test \(f\)
becomes \(f(b_V(z))|b_V'(z)|^{2-d}\). For the uniform
mass bound use nonnegative plateaus on separated boxes
slightly larger than the compact product, at one fixed
sufficiently small thickness. The \(C^1\) chart estimate
guarantees that the product of pulled-back plateaus dominates
a fixed positive multiple of the indicator of the compact
product. Positivity and \eqref{ward:spinring} therefore
bound the \(\mu_L\)-mass there for all large \(L\).
Taking larger plateaus if needed yields local finiteness
on any fixed compact subdisk for a fixed \(L\): on that
compact the chart derivative has a positive lower bound
by distortion, and the upper plateaus may cover the
whole outer disk of the ring. The all-order plane moment
bounds apply to these plateaus as well.

For smooth tests on the separated compact product, use
the mass bound on an enlargement to replace the pulled
tests by the original ones, with error
\(O(\eta+L^{-1})\). The mass bound here was obtained at
one fixed thickness, so it also applies when the thickness
in this comparison is taken smaller. Send \(L\to\infty\)
and then \(\eta\downarrow0\). This proves the claimed
convergence along arbitrary radii, uniformly on compact
families of smooth tests by the mass bound and uniform
approximation in sup norm. Only the mixing of the
uncolored ensemble enters \eqref{ward:spinring}.

\subsection{The Ward functional in the spin space}\label{ward:projection}

For a point word with sites \(x_i\) in the disk, define
\begin{equation}\label{ward:functional}
 \mathcal W(X)=\sum_i
 \big(x_i^3\partial_{x_i}+3h x_i^2\big)S(X).
\end{equation}
For smeared words we integrate this expression against their
test functions. We prove that
\begin{equation}\label{ward:norm}
 |\mathcal W(X)|^2\le \frac25\|X\|^2 .
\end{equation}

In the reciprocal coordinate count the reflected detector
trace at scale \(r\), and rescale that trace to unit size.
For its exterior inverse chart write
\(m(z)=z+b+k/z+\cdots\), so \(b=-A\) in the earlier
notation. A map from the observation component in the
physical coordinate to the disk of radius \(L=1/(rR)\)
is
\[
 g_r(z)=\frac{1}{r m(1/(rz))}
       =z-rb z^2+r^2(b^2-k)z^3+O(r^3).
\]
The window bounds and univalence give uniform remainders
on the observation box and on a fixed enlargement of it,
which lie in the component for sufficiently small \(r\).
If \(\mathcal P_g\) denotes transport of a product of
tests to the image under \(g\), then each factor of the
transport is \(f(g^{-1}(z))|(g^{-1})'(z)|^{2-d}\).
The conditional expectation of the spin word is thus
\(\mu_L(\mathcal P_{g_r}X)\), using \(X\) here for
its tensor of tests. The unnormalized pairing is
\begin{equation}\label{ward:mixed}
 \mathbf E[(\Theta A_r)X]
  =\int F(\gamma)
       \mu_{1/(rR)}(\mathcal P_{g_r}X)\,d\nu(\gamma).
\end{equation}

For \(g(z)=z+tv(z)\) write \(\mathcal D_v\) for
the \(t\) derivative of the transport at zero.
On a product test \(f\) it is
\[
 \mathcal D_v f=-\sum_i
       \big(v(x_i)\partial_{x_i}+(1-h)v'(x_i)\big)f.
\]
Integration by parts against the smooth separated plane
correlation gives
\begin{equation}\label{ward:transport}
 \int S\,\mathcal D_v f
 =\int f\sum_i
       \big(v(x_i)\partial_{x_i}+h v'(x_i)\big)S.
\end{equation}
The Taylor expansion of the transported test has a
uniform \(O(r^3)\) sup-norm remainder on a slightly
larger separated compact product. Rotation preserves
\(R\) and sends \((b,k,F)\) to
\((e^{i\theta}b,e^{2i\theta}k,e^{-2i\theta}F)\).
Averaging the integrand of \eqref{ward:mixed} over
rotations thus kills all coefficients through degree
two except the holomorphic quadratic coefficient.
Its value after dividing by \(r^2\) is
\[
 \left.
 \frac{b^2}{2}\partial_t^2\right|_0
      \mathcal P_{z/(1+tz)}X - k\mathcal D_{z^3}X .
\]
Indeed the Möbius map \(z/(1+rbz)\) has quadratic
and cubic coefficients \(-rb\) and \(r^2b^2\).
The remaining cubic correction contributes the first
variation with coefficient \(-r^2k\). The mass
bound of Section~\ref{ward:diskspin} absorbs the
uniform remainder. The surviving fixed derivative
tests can now be evaluated in the plane limit,
uniformly for \(L=1/(rR)\) because \(R\) stays in
a compact positive interval. The Möbius term has zero plane
integral by Möbius covariance. By \eqref{ward:transport}, the second
term after integration is \(-M\mathcal W(X)\).
We obtain
\[
 \lim_{r\downarrow0}\mathbf E[(\Theta B_r)X]
     =\mathcal W(X).
\]
Combining \eqref{ward:reflection} and \eqref{ward:twoloop}
proves \eqref{ward:norm} for smooth smeared words.
Shrinking smooth approximate identities gives the same
inequality for point words by real analyticity of the
separated correlations and continuity of the reflected
Gram kernels. Words containing zero follow by approaching
zero within the disk using the same Gram continuity.

The bound kills null words and gives the Riesz vector
\(t\) with \(\langle t,X\rangle=\mathcal W(X)\).
Since \(\mathcal W(D_qX)=q^2\mathcal W(X)\) for
\(0<q<1\) by dilation covariance, self-adjointness
gives \(D_qt=q^2t\).

For an isolating unit disk centered at zero and exterior
sites \(y_i\), pair \(t\) with the reflected word at
\(x_i=1/\bar y_i\) with the factors \(|y_i|^{-2d}\),
and conjugate the functional as prescribed by the radial
inner product. The chain rule sends the cubic derivative
to \(-y_i^{-1}\partial_{y_i}\). Differentiating the
metric factor in the transformed correlation adds
\(-d/y_i^2\) to \(3h/y_i^2\), leaving \(h/y_i^2\).
Translate and rescale an isolating disk centered at \(p\)
with radius \(s\), using the representative \(s^{-2}t\)
in unit coordinates. The resulting insertion \(T\) obeys
\begin{equation}\label{ward:identity}
 S(T(p)X)=
 \sum_i\left(\frac{h}{(p-x_i)^2}
          +\frac{1}{p-x_i}\partial_{x_i}\right)S(X),
 \qquad \|t\|^2\le\frac25 .
\end{equation}
All exterior sites are separated and strictly outside
the chosen disk. The expression in \eqref{ward:identity}
is independent of the disk. Spectators at infinity are
understood in the reciprocal chart by metric-normalized
limits, using the same reflected Gram continuity.

\section{The stress modes and the central charge}\label{vir:modes}

Write \(H\) for the radial spin space and \(\mathcal D\) for its ordinary
word span, including the vacuum \(\Omega\). The scalar product is conjugate
linear in its first entry. We use the conventions \(D_r=r^E\) and
\(R_\theta=e^{i\theta J}\), with \(E\geq 0\) and \(J\) integral. For a
spin word \(X\), write \(S(X)\) for its correlation. The spins have
dimension \(d=2/15\) and chiral weight \(h=1/15\). The unit thermal state
\(\varepsilon\) has dimension \(4/5\) and rotation weight zero.

The Ward vector from the preceding construction will be denoted by \(t\).
In a disk of radius \(s\) centered at \(p\), the local coordinates of the
insertion \(T(p)\) are \(s^{-2}t\). Put \(C=\|t\|^2\leq 2/5\).
The defining identity, for every exterior spin word \(X\), is
\begin{equation}\label{vir:ward}
 S(T(p)X)=\sum_i\left(\frac{h}{(p-x_i)^2}
             +\frac{\partial_{x_i}}{p-x_i}\right)S(X).
\end{equation}
Derivatives in this formula are holomorphic coordinate derivatives. If the
construction starts in a larger reflection space, we take its orthogonal
projection to \(H\). This preserves \eqref{vir:ward} and the upper bound.
Ordinary spin words are norm-smooth at separated sites, by differentiation
of their Gram kernels. We use the spin normalization of the preceding
sections throughout. In particular we use the separated-site convergence
and the cluster-neutrality rule of \cite[Theorem~1.1 and Section~3]{T6}.

\subsection{Bounded insertion between reflection spaces}

Let \(H(B)\) denote the reflection space of a round disk \(B\) on the
sphere, identified with \(H\) by a Möbius chart. For a word combination
\(V\) in \(\{\operatorname{Im}w>b\}\) and
\(0<\operatorname{Im}z<b\), one has
\begin{equation}\label{vir:strip}
 \|\sigma^\pm(z)V\|_{\{\operatorname{Im}w>0\}}
 \leq K_0\min(\operatorname{Im}z,b-\operatorname{Im}z)^{-d}
                \|V\|_{\{\operatorname{Im}w>b\}} .
\end{equation}
Here \(K_0\) is independent of the word combination, the line height,
and the sites. More generally, if \(k\) strip marks admit mutually
separated squares of radius \(\eta r\) inside the strip, then multiplying by
those \(k\) spins has norm bounded by \(K(k,\eta)r^{-kd}\).

To prove this, use a lattice with a through-vertex reflection line and
symmetric rows at heights tending to \(b,-b\). At fixed mesh and finite
width, take the limit of free rectangles as the height tends to infinity.
The horizontal row interactions can be split evenly between the two
adjacent transfer matrices. The resulting matrix \(M\) is symmetric and
strictly positive. If \(Mv=\lambda v\) is its positive normalized leading
eigenvector, the limiting row chain has stationary weights \(v_i^2\) and
transitions \(M_{ij}v_j/(\lambda v_i)\). This follows by inserting the
leading eigenprojection at each far end of the rectangle. The chain is
reversible, so conditional on one row its two sides are independent
reflected copies.

Condition the reflected product on the two rows. The upper and lower
conditional means depend on their own rows, and the central region is
independent of the outer regions given the two rows. For the central
product condition outside disjoint squares around each mark and each
reflected mark. The Gibbs property gives independent interiors. The
following prescribed-perimeter bound bounds the modulus of the conditional expectation of each
raw spin by a constant times the plane one-arm probability to that
square radius, uniformly in the two rows.
Indeed the bond law for prescribed colours is the fully wired FK law
conditioned on compatibility. No original open path may join differently
coloured perimeter sites, testing the paths before identification.
Only components disjoint from the perimeter have a choice among three
colours. Compatibility is decreasing, so positive association gives
domination by the fully wired law on increasing events. The conditional
spin mean is zero off connection to the perimeter and has modulus at
most one otherwise. Bound this connection by reaching a fixed fraction
of the box radius, then apply buffered comparison
\cite[Proposition~2.9]{DM} and the bounded-ratio arm estimates.
The per-site normalization at
mesh \(1/M_0\) is a fixed amplitude times the reciprocal of the one-arm
probability to \(M_0\) lattice spacings, up to a factor tending to one.
Thus at fixed physical square radius \(s\) the normalized bound in the
mesh limsup is a universal constant times \(s^{-d}\), by the one-arm
ratio \cite[Proposition~4.1]{T6}. For one strip spin take \(s\) a fixed fraction of the minimum in
\eqref{vir:strip}. For \(k\) spins take \(s\) a fixed fraction of
\(\eta r\). The \(2k\) central bounds multiply. Cauchy--Schwarz bounds
the expectation of the absolute product of the outer conditional means
by the geometric mean of their second moments. By reversibility each
second moment equals the word moment reflected across its own row.

At fixed mesh the limit as the width tends to infinity is the free plane
moment. For each spin monomial the cluster-neutrality event is increasing
under the addition of connections. Free-volume monotonicity sandwiches
its moment in every rectangle containing a given square between the free
square moment and the plane moment. Taking increasingly large squares
proves the claim term by term for finite linear combinations. We may now
take the mesh limit at the separated sites. This order of limits gives
\eqref{vir:strip} and the grouped estimate.

For a separated word \(Z\) and a point \(p\) in a round disk \(B\),
there is a smaller round disk \(B'\) containing \(p\) and a constant \(K_Z\)
such that
\begin{equation}\label{vir:insert}
                  \|ZV\|_{B}\leq K_Z\|V\|_{B'}
\end{equation}
for all word combinations in \(B'\). Indeed, put \(p=0\) in the unit disk,
and rotate a spectator of largest modulus to the negative radius. For
the Cayley map \(i(1+w)/(1-w)\), the height is
\((1-|w|^2)/|1-w|^2\). The chosen site is strictly below all the other
sites and the center. Choose a line between its height and theirs and
apply \eqref{vir:strip}. Repeat in the resulting smaller disk. The final
region contains a closed neighborhood of \(p\), in which we take \(B'\).
Restriction to \(B'\) costs at most one by the disk-embedding contraction.
All cuts have positive slack, so the constants and local charts can be
chosen uniformly near a given separated configuration. If instead a
group of \(k\) spectators of diameter \(O(r)\) converges to one point
away from \(p\), and its mutual distances are bounded below by \(\eta r\),
a cut separating its limiting point from \(p\) removes the entire group
at cost \(O(r^{-kd})\). The spin factors of the regular Möbius chart
are bounded on the group. For later use, if the input disk and output
disk are concentric around zero and their radii strictly bracket the
radius of a single spectator, the same Cayley argument separates the
whole input disk from the spectator. The bounds are uniform when the
spectator ranges in a closed subannulus between the radii.

By completion, \eqref{vir:insert} permits arbitrary vectors in the
small disk to be inserted amid the ordinary spectators in the larger
disk. In particular it gives \(T(p)Z\) as a Hilbert vector, locally
continuously at separated positions. To verify continuity one can first
use finite-word approximants in a fixed local chart, then use the
locally uniform insertion bounds. The covariance of \eqref{vir:ward}
under Möbius maps follows by the chain rule. The transformed quadratic
differential has the prescribed principal parts, and the three global
spin Ward identities give decay of order four at infinity. Their
difference therefore vanishes. By testing against exterior words this
also proves the tensor law for the local vector and compatibility with
restriction to nested disks. Radial reflection sends the stress to its
adjoint at \(1/\bar p\) with factor \(\bar p^{-4}\). In particular
\(D_rt=r^2t\) and \(R_\theta t=e^{2i\theta}t\). Charge symmetry and
\eqref{vir:ward} put \(t\) in charge zero. The conjugate construction,
using complex conjugation of the scalar Ward identity, gives
\(\bar T\) with weights \((0,2)\) and the same vector norm.

Testing \(T(p)Z\) against reflected words gives holomorphic functions
of \(p\) away from the marks. Local boundedness and density give
weak, hence norm, holomorphy. To define two-stress correlations, choose
a circle separating the two centers and avoiding the ordinary marks.
Use \eqref{vir:insert} on either side and pair by reflection. For each
stress, approximation by words in a sufficiently small disk gives a
locally uniform limit when the other insertion is held fixed. Nested
charts give the same limits by contraction and compatibility of the
local vector, which was tested against all exterior words. For two
choices of separating circle take the same small disks and approximants
inside the prescribed sides of both circles. The finite-word pairings
agree, so the limits also agree. This construction proves separate
holomorphy in the holomorphic stress variables. For a conjugate stress
it gives antiholomorphy in that variable.

\subsection{The two-insertion identity}

First we prove a spin cluster limit used to control the stress
collision. Suppose \(F\) is a fixed word away from zero and \(Z_r\)
consists of \(k\) spins at \(rz_i\), where the \(z_i\) range in a
compact separated set. Then
\begin{equation}\label{vir:cluster}
 r^{kd}S(FZ_r)-S(F)r^{kd}S(Z_r)\longrightarrow 0.
\end{equation}
For nonzero charge of \(Z_r\) the second term is zero and the first
vanishes by the charged energy floor, using a disk between the words.
For neutral \(Z_r\) we may take \(F\) neutral by charge symmetry. We use
the plane FK circuit estimates \cite[Theorem~2.1]{DM} and relative
mixing \cite[Theorem~5 and the following estimate]{DST}. Absence of a surrounding open circuit between radii
\(l,m\) has probability tending to zero as \(m/l\to\infty\), uniformly
in the inner radius in lattice units. The relative mixing input is
\[
 \bigl|\mathbb P(A\cap B)-\mathbb P(A)\mathbb P(B)\bigr|
  \leq \eta(v/m)\mathbb P(A)\mathbb P(B),
  \qquad \eta(s)\longrightarrow0 .
\]
Here \(A\) is measurable in the \(m\)-box, \(B\) is measurable off the
\(v\)-box, and the bound is uniform over the indicated events and
radii. The estimates apply at lattice scales before the mesh limit.

Choose radii \(l,m,v,w\) of orders \(Ar,r^{2/3},r^{1/3},c_0\), with
all inner marks inside the first box and the outer marks outside the
last. Check neutrality of the inner marks with edges inside the
\(m\)-box only and of the outer marks with edges outside the \(v\)-box
only. The conjunction of these checks implies global neutrality. In
the reverse direction, on global neutrality an open circuit between
\(l,m\) joins every near marked component that can leave the
\(m\)-box. Any other near marked component stays inside the box and is
neutral. All near marks have total charge zero, so the joined component
is neutral as well. The outer check follows the same way using a
circuit between \(v,w\). Both circuit failures are decreasing events.
Positive association, applied against the increasing neutrality event,
bounds the exceptional probability relative to the probability of
global neutrality. The same circuit argument compares each local event
to the corresponding full-plane single-group neutrality with vanishing
relative error. Relative mixing factors the two local events. Passing
first to the mesh limit gives \eqref{vir:cluster}, since the scaled
single-group moments are bounded by covariance and separation. The
proof also works in a regular chart at infinity, with the factors of
the coordinate change, and the errors are uniform on compact separated
families of the inner configurations.

Write \(G(y;X)=S(T(y)X)\). As a function of \(p\), the principal parts
of \(S(T(p)T(y)X)\) at ordinary sites \(x_i\) are
\begin{equation}\label{vir:spinparts}
        \frac{hG(y;X)}{(p-x_i)^2}
                    +\frac{\partial_{x_i}G(y;X)}{p-x_i}.
\end{equation}
Approximate \(T(y)\) in a small disk disjoint from \(x_i\). For each
approximant the assertion is \eqref{vir:ward}. On fixed small circles
about \(x_i\), the bounded insertion argument gives locally uniform
convergence. All Laurent tests therefore pass to the limit. For the
simple coefficient take the derivative of the approximating \(G\)
first in distributions in \(x_i\). The limiting contour integral is
continuous and \(G\) is smooth by \eqref{vir:ward}, so the resulting
identity holds pointwise.

At the other stress center we claim
\begin{equation}\label{vir:centralpole}
      \lim_{p\to y}(p-y)^4S(T(p)T(y)X)=C S(X).
\end{equation}
Translate and divide by \(p-y\) to bring the stress centers to zero and
one. In a fixed chart regular at infinity the spectators now group
near one point, with mutual distances comparable to \(r=|p-y|\).
The transformed spectator factors are \(O(r^d)\) apiece. Choose a
separating circle with the entire group strictly on one side. The
error of approximating either stress by its ordinary words is uniform
in \(r\), by the grouped insertion bound and the cancellation of its
factor \(O(r^{-kd})\) by the \(k\) spectator factors. For each fixed
pair of approximating words use \eqref{vir:cluster} to factor off the
spectator moment. The metric factors reconstruct \(S(X)\) in the
original coordinates. In the limit of the approximants the two-point
factor is \(S(T(1)T(0))=C\), by reflection and covariance. This proves
\eqref{vir:centralpole}, including for a nonneutral \(X\), when both
sides vanish by charge symmetry.

The quadratic-differential law gives order-four decay in \(p\) at
infinity. Hence
\begin{equation}\label{vir:doubleward}
\begin{split}
 S(T(p)T(y)X)={}&\frac{C S(X)}{(p-y)^4}
     +\left(\frac{2}{(p-y)^2}+\frac{\partial_y}{p-y}\right)G(y;X)\\
    &+\sum_i\left(\frac{h}{(p-x_i)^2}+
             \frac{\partial_{x_i}}{p-x_i}\right)G(y;X).
\end{split}
\end{equation}
The right side has that same decay by the global identities for the
covariant function \(G\), in which the insertion at \(y\) has weight
two. By \eqref{vir:spinparts} and \eqref{vir:centralpole}, subtraction
leaves a possible pole of order at most three at \(y\) and no other
finite poles. Such a function with order-four decay at infinity is
zero. For the mixed identity with \(\bar T(y)\), the same argument
applies with a vanishing two-point factor by the distinct weights.
The group estimate gives \(o(|p-y|^{-4})\) in place of the fourth-order
term. The conjugate Ward insertion has holomorphic weight zero at
\(y\) and depends antiholomorphically on it, so the spin principal parts
already have fourth-order decay at infinity. Subtraction again leaves
at most a third-order pole and therefore zero. In particular there is
no mixed collision pole in either chirality.

\subsection{Contour operators on a common domain}

For \(n\in\mathbb Z\) and \(V\in\mathcal D\), put
\begin{equation}\label{vir:contour}
           L_nV=\frac{1}{2\pi i}\oint z^{n+1}T(z)V\,dz .
\end{equation}
The centered circle encloses the word and is strictly inside the unit
disk. Equation \eqref{vir:insert} makes the integral a genuine Hilbert
vector, and holomorphy makes it independent of the admissible radius.
Reflection of the contour and the radial adjoint factor give
\(\langle W,L_nV\rangle=\langle L_{-n}W,V\rangle\) for ordinary words.
This shows that the integral descends to the null quotient and is
closable. We keep the notation for its closure. Conjugate contours give
\(\bar L_n\), with the same adjoint relation.

Changing the circle by dilation or rotation gives
\begin{equation}\label{vir:covmodes}
 L_nD_r=r^nD_rL_n,\qquad
 L_nR_\theta=e^{in\theta}R_\theta L_n,\qquad
 L_0=(E+J)/2,\quad \bar L_0=(E-J)/2
\end{equation}
on ordinary words. For the barred modes the sign in the rotation factor
is reversed. The zero-mode equalities follow from the Ward residues.
The holomorphic zero mode differentiates along \(z\partial_z\) with
weight \(h\) per spin, which is half the sum of the radial and rotation
generators on the full word. Norm-smoothness at separated sites
justifies the derivatives at the identity. The same contour calculation
gives the complex translation \(L_{-1}\) on ordinary words.

For \(W,V\in\mathcal D\) use two radii in the annulus between \(V\) and
the reflected \(W\). One order gives
\(\langle L_{-m}W,L_nV\rangle\), the opposite order gives
\(\langle L_{-n}W,L_mV\rangle\). In \eqref{vir:doubleward} the
fourth-order pole contributes \(C(m^3-m)/6\) when \(m+n=0\).
The double pole contributes \(2(m+1)\) times the combined mode, while
integration by parts of the residue with \(\partial_yG\) contributes
\(-(m+n+2)\) times that mode. With \(c=2C\) we obtain the form
\begin{equation}\label{vir:modeform}
\begin{split}
 &\langle L_{-m}W,L_nV\rangle-\langle L_{-n}W,L_mV\rangle\\
 &\quad=(m-n)\langle W,L_{m+n}V\rangle
   +\frac{c}{12}(m^3-m)\mathbf 1_{\{m+n=0\}}\langle W,V\rangle .
\end{split}
\end{equation}
The barred modes obey the conjugate identity. The mixed form is zero.
Indeed the spin principal-part formula for the mixed correlator
extends across the common circle of its two independent contour
variables, with no pole at their collision. The two radial orders
give the same integral. These form computations use two separated
insertions directly.

To pass from forms to operators, let
\[
 P_{b,j}=\mathbf 1_{[0,b]}(E)\mathbf 1_{\{j\}}(J),
 \qquad H_{b,j}=P_{b,j}H,\qquad H_b=\mathbf 1_{[0,b]}(E)H.
\]
A negative upper endpoint gives the zero projection. For \(v\in\mathcal
D\), the closures satisfy
\begin{equation}\label{vir:projection}
                    L_nP_{b,j}v=P_{b-n,j-n}L_nv .
\end{equation}
For a fixed finite list of modes this holds with a common graph
approximation. First take Fourier projections in the rotation
identity by Riemann sums, which converge in each graph by strong
continuity. For \(0<r<1\), approximate the cutoff of \(D_r\) at \(r^b\)
by uniformly bounded polynomials on a compact interval containing
the spectra of \(D_r\) and of all \(r^nD_r\) in the list. For instance,
take continuous ramps equal to one at and above \(r^b\), vanishing a
shrinking distance below it, and approximate the ramps uniformly.
Spectral dominated convergence and \eqref{vir:covmodes} give
\eqref{vir:projection}. The barred identity has angular shift \(+n\).
All approximants before the limit are ordinary word combinations.
The form and adjoint identities thus hold on finite sums of the
projected ordinary word cores, as do the zero-mode equalities.

In fact \(H_{b,j}=0\) for \(|j|>b\). If \(j<-b\), the space
\(H_{b-1,j-1}\) is zero by induction in unit intervals of \(b\),
starting with negative upper endpoint. Thus \(L_1=0\) on the projected
core of \(H_{b,j}\). But \eqref{vir:modeform} would then give
\(\|L_{-1}v\|^2=\langle v,(E+J)v\rangle<0\) for a nonzero core vector
there. Use \(\bar L_1\) for \(j>b\) to get the other half of the claim.
Consequently \(H_b\) has a dense core of finite sums of these
projected words and \(0\leq L_0,\bar L_0\leq b\) on it.

For \(n\geq 1\) the form identity gives the increment
\begin{equation}\label{vir:increment}
 \|L_{-n}v\|^2=\|L_nv\|^2+
        2n\langle v,L_0v\rangle+
        \frac{c}{12}(n^3-n)\|v\|^2 .
\end{equation}
On the projected core \(L_n\) takes \(H_b\) to \(H_{b-n}\) and is
zero for \(b<n\). When \(L_{-n}\) is bounded on \(H_{b-n}\), adjointness
against its dense projected core bounds \(L_n\) on \(H_b\) by the
same norm. Equation \eqref{vir:increment} then bounds \(L_{-n}\).
Induction over intervals of length \(n\) and closedness prove both
bounds on every \(H_b\). In fact the increase in the squared norm
bound is at most \(2nb+cn^3/12\) at each step. Summing at most
\(1+\lfloor b/n\rfloor\) such increments gives a constant \(K\),
independent of \(b,n\), for which
\begin{equation}\label{vir:energybound}
 \max\big(\|L_{\pm n}|_{H_b}\|,\|\bar L_{\pm n}|_{H_b}\|\big)
                  \leq K(1+b+n)^2\qquad (n\geq 1).
\end{equation}
Here each sign is bounded separately. The complex translation and
zero modes also obey polynomial bounds by this estimate and
\eqref{vir:covmodes}.

The modes preserve \(\bigcup_b H_b\). Equations
\eqref{vir:modeform} and \eqref{vir:projection} pass to all bounded
energy inputs by continuous approximation on the respective bands.
In particular \eqref{vir:modeform} is the Virasoro commutator on this
domain, with \(L_n^\ast\) agreeing with \(L_{-n}\) there. The same
argument yields the barred relations and \([L_m,\bar L_n]=0\).
The spectral shifts are \(-n\) in the relevant chiral energy and zero
in the other, by \eqref{vir:projection} and \eqref{vir:covmodes}.
These conclusions concern the Lie algebra on the bounded-energy
domain.

\subsection{Equality in the Ward norm bound}

The spins at zero and the unit thermal state are highest-weight
vectors in both chiralities. Their energies are below one, so every
positive mode kills them. The thermal chiral weight is \(e=2/5\).
The Gram matrix of \(L_{-2}\varepsilon,L_{-1}^2\varepsilon\),
by the commutator and adjoint identities, is
\[
     \begin{pmatrix}4e+c/2&6e\\6e&4e(2e+1)\end{pmatrix}.
\]
In particular
\begin{equation}\label{vir:thermalnull}
       \|(L_{-2}-\tfrac56L_{-1}^2)\varepsilon\|^2
                    =\tfrac12(c-4/5).
\end{equation}
Positivity implies \(c\geq 4/5\), so the upper bound on \(C\) gives
\(c=4/5\) and \(C=2/5\). If \(t\) was projected from a larger space
with the same norm bound, equality forces it to belong to \(H\).

The zero-energy space is the vacuum line. Indeed,
\eqref{vir:cluster} on radial matrix elements yields the weak limit
of \(D_r\) on neutral words as the vacuum projection, while the
charged floor gives zero on charged words. The spectral theorem and
density give the claim. Also \(L_{-2}\Omega=t\) and
\(L_{-1}\Omega=0\) by \eqref{vir:contour} and holomorphy at the vacuum.

Let \(U\) be the weight-two angular vector from the normalized
symmetric conjugate pair. Then \(\langle t,U\rangle=h\).
For the pair at \(w/2,-w/2\), multiply the Ward formula by \(p^4\)
and let \(p\to\infty\). The Ward functional on the pair multiplied
by \(|w|^{2d}\) is \(h w^2\), from its unit two-point amplitude.
Taking the second harmonic and dividing by \(|w|^2\) proves the
claim. Set \(u=U-(h/C)t\). It has energy and rotation weight two
and is orthogonal to \(t\). Hence \(L_nu=0\) for \(n>2\), and
\(L_2u=0\) because its vacuum coefficient is \(\langle t,u\rangle\).
Also \(L_1t=0\) by the vacuum commutator. For \(U\), test \(L_1U\)
against ordinary words by adjointness with \(L_{-1}\).
This adjointness passes to \(U\) in the closure. The holomorphic
translation derivative of the pairing vanishes by global primarity
of \(U\) at infinity. Thus \(L_1U=0\).

For a highest-weight vector of chiral weight two and central charge
\(4/5\) the following Gram test forces its norm to vanish. In the
ordered list \(L_{-4},L_{-3}L_{-1},L_{-2}^2,L_{-2}L_{-1}^2,L_{-1}^4\)
applied to \(u\), the Gram matrix multiplied by \(25\) is
\[
 \|u\|^2
 \begin{pmatrix}
 500&700&1260&1800&6000\\
 700&1960&1500&5000&21600\\
 1260&1500&5208&7440&28800\\
 1800&5000&7440&20000&96000\\
 6000&21600&28800&96000&504000
 \end{pmatrix}.
\]
The entries follow by commuting \(L_m\) through a leading \(L_{-k}\)
with increment \((m+k)L_{m-k}+\frac{c}{12}(m^3-m)
\mathbf 1_{\{m=k\}}\), evaluating \(L_0\) as two plus the level to
its right, and discarding positive modes reaching \(u\).
The quadratic form on \((-35,23,15,-13,1)\) is
\(-21860\|u\|^2\) for the scaled matrix. Therefore
\begin{equation}\label{vir:rigidity}
                     U=t/6,\qquad N=\|U\|^2=1/90 .
\end{equation}

\section{Highest weights and the spin null relation}\label{vir:spectrum}

Write \(H_{\rm hol}=L_0\), \(H_{\rm anti}=\bar L_0\), and set
\(h(x)=(x^2-1)/120\). We first give a highest-weight decomposition
without a discreteness assumption. Consider a closed subspace in a
bounded energy band that reduces the energy and rotation spectral
measures and is killed by all positive modes. Each fixed descendant
Gram form within one chirality, applied to a vector in this
subspace, is the integral of its highest-weight Gram polynomial
against that vector's chiral spectral measure. This follows by
commuting the finitely many modes, with positive modes killing the
input. If a Gram form were negative at a chiral support point, its
continuity and the reducing property would give a nonzero vector
supported in a small spectral interval with a negative Gram form.
Thus at every support point the highest-weight Verma Gram forms
are positive semidefinite. Friedan--Qiu--Shenker's unitarity
classification \cite[Theorem~1, (4)--(5)]{FQS}, with \(m=5\)
and \(c=4/5\), restricts each chiral support to
\begin{equation}\label{vir:kaclist}
  \{h(x):x\in\{1,2,3,4,7,8,9,13,14,19\}\}.
\end{equation}

Take the closed span of all joint primary eigenvectors and their
finite ordered descendants. It reduces the spectral measures since
the descendants are joint eigenvectors. Its orthogonal complement
in any bounded band is invariant under the modes with the
appropriate band shifts, by adjointness against these descendants.
If the complement is nonzero, take the first nonempty spectral
band \([j,j+1)\) in it for integral \(j\geq0\). Its whole range is
annihilated by positive modes. The two finite supports from
\eqref{vir:kaclist} yield a joint primary eigenvector in the
complement, a contradiction. On choosing orthogonal primary
lines in each joint primary space, their descendant modules are
orthogonal. Indeed commuting modes back to the primary vectors
gives their primary scalar products times the Gram coefficients.
The two chiral Gram forms factor because the modes commute.
Within each chiral cyclic module a proper invariant submodule
would contain a nonzero lowest-level vector killed by positive
modes. Such a vector at positive level is orthogonal to every
descendant, by moving at least one negative mode to its adjoint.
At level zero it would generate the entire module. Here an
invariant submodule decomposes by level by polynomial interpolation
in \(L_0\) on its finite vectors. This proves irreducibility of
the algebraic cyclic module after discarding vectors of zero norm.
We obtain a Hilbert sum of products of the two chiral irreducibles,
with primary multiplicity spaces.

\subsection{A level-six relation}

For either spin \(s=\sigma^\pm(0)\), use \(L_{-\lambda}\) for the
ordered product of negative modes with indices given by the digits
of \(\lambda\), acting from right to left. Then
\begin{equation}\label{vir:null}
  \sum_{\lambda} A_\lambda L_{-\lambda}s=0.
\end{equation}
The coefficients are given by
\[
  \begin{array}{c|rrrrrr}
   \lambda&111111&21111&2211&222&3111&321\\ \hline
   A_\lambda&10125&-103950&156240&-55296&91350&35880\\[2pt]
   \lambda&33&411&42&51&6\\ \hline
   A_\lambda&-81640&-232200&229200&-26880&94560
  \end{array}
\]
The finite check is as follows. Apply \(L_m\) to each column by
moving it through the first negative mode \(L_{-k}\), using
\[
 [L_m,L_{-k}]=(m+k)L_{m-k}
             +\mathbf 1_{\{m=k\}}\frac{m^3-m}{15}.
\]
The last summand denotes the scalar times the identity. On an
ordered suffix \(w\), \(L_0\) evaluates to \(1/15+|w|\), where
\(|w|\) is the sum of the indices of its negative modes. Positive
modes reaching \(s\) give zero. Reorder an ascending pair \(i<j\)
by \(L_{-i}L_{-j}=L_{-j}L_{-i}+(j-i)L_{-i-j}\).
For \(m=1\) the rows of the resulting coefficients are
\(11111,2111,221,311,32,41,5\), and for \(m=2\) they are
\(1111,211,22,31,4\). In each row the scalar product with the
displayed \(A_\lambda\) is zero. The positive modes are generated
by \(L_1,L_2\), so the entire combination is orthogonal to all
level-six descendants and in particular to itself. This proves
\eqref{vir:null}. The conjugate relation holds in the other
chirality for each spin.

\subsection{Transfer to three-point matrix elements}

Consider a primary ket \(v\) at zero of weights \((a,\bar a)\)
and a primary bra \(u\) at infinity of weights \((b,\bar b)\).
Place an ordinary spin between concentric input and output circles
of radii strictly bracketing \(|z|\), and use \eqref{vir:strip}
in the associated Cayley chart. This is a bounded operator
between the two reflection spaces, uniformly for \(z\) in
a closed subannulus. For the exterior vector use the reciprocal
coordinate at infinity. An energy eigenvector at a center has
its physical normalization in a local disk of radius \(r\)
after multiplying its local-coordinate representative by the
inverse power \(r^{-E}\) on that eigenvector. Compatibility on
nested disks follows from the spectral dilation law. We write
\(\langle u,\sigma(z)v\rangle_{\rm phys}\) for the resulting
coordinate-normalized matrix element. By dilation and rotation
it is
\begin{equation}\label{vir:threepowers}
    M z^\beta\bar z^{\bar\beta},
    \qquad \beta=b-a-h,\qquad \bar\beta=\bar b-\bar a-h .
\end{equation}
The powers are interpreted locally with conjugate angle
coordinates. Single valuedness follows from the integer rotation
weights.

We describe carefully how to use \eqref{vir:null} in this matrix
element. For exterior ordinary words, prefix a local
\(L_{-n}\), \(n\geq1\), to a bounded-energy state at \(z\).
Its pairing is the negative sum of exterior primary differentials
with vector field
\[
                   f_z(w)=(w-z)^{1-n}.
\]
The differential at a spin at \(w\) is
\(f_z(w)\partial_w+h f_z'(w)\).
For an ordinary interior word this follows by the local contour
formula, deforming the isolating circle to the exterior spin
sites and using fourth-order decay at infinity. For the bounded
energy state it follows by graph approximation in its local
disk. The exterior derivatives are tests by norm derivatives
of ordinary reflected words. The local disk powers in the
contour and the normalization cancel by the level shift.
Iterating gives differential identities for each finite string
of negative modes at the spin. In particular the combination in
\eqref{vir:null} gives zero against all exterior ordinary words.

To pass from those ordinary words to \(u,v\), consider first an
analytic vector field \(f(w)=\sum_{m\geq-1} f_m w^{m+1}\) near
zero. On an ordinary word in that disk its summed primary
differential is \(\sum_{m\geq-1} f_m L_m\), by residues. In
disk coordinates of radius \(r\) the coefficient is \(f_m r^m\).
In the reciprocal coordinate \(\zeta\) at infinity the field
is \(-\zeta^2 f(1/\zeta)\), with the primary derivative of
the transformed spin factor included. This follows from the
chain rule and is equivalently the conjugate action on the
reflected bra. For \(f_z\) above this transformed field
vanishes to order at least two at zero. On smaller disks
the coefficients in each expansion decay geometrically in the
nonnegative indices, uniformly for \(z\) in compact
subannuli. This is true as well for each fixed derivative in
\(z\) used in the finite calculations.

Every fixed finite product of these series is bounded after input
damping by \(D_\rho\) for \(0<\rho<1\). In fact on the band
\([j,j+1)\) a product of \(k\) modes with signed indices
\(m_1,\ldots,m_k\) has norm bounded there by
\[
                 K_k(1+j+\textstyle\sum_i |m_i|)^{2k},
\]
using \eqref{vir:energybound} successively on the shifted
bands and the zero-mode formula. Multiplication by \(D_\rho\)
contributes at most \(\rho^j\) on the band. Summing these bounds
over \(j\) and the geometrically decaying coefficients proves
absolute convergence in operator norm of the damped series
and of the fixed products. For ordinary words in a strict
subdisk one can factor their norm-smooth families through such
damping. In a composition of exterior differentials, apply
the innermost differential first to the ordinary word vector
by the residue identity. That operator is independent of the
word coordinates, so the next differential acts on the word
inside it. Thus the mode products on a given test word have
the reversed composition order. For finite sums this follows
by differentiating in the graph norms, and the damped product
bounds give the statement for the analytic fields. Finally,
each finite-energy eigenvector is a scalar multiple of its
damped vector. Approximating the undamped eigenvectors by
ordinary words and passing through the bounded damped products
and the annular spin pairing proves the transfer to \(u,v\).
In particular the argument uses only bounded multiplication by
the ordinary spin across a bracketing annulus and bounded
compositions after damping.

For a primary pair the outer primary differential associated to
\(f_z\) vanishes, because the reciprocal field begins at degree
two. At zero only \(f_z(0)L_{-1}+f_z'(0)L_0\) survives,
in physical coordinates. If the spin descendant already at
\(z\) has level \(\ell\), its holomorphic exponent is
\(\beta-\ell\) by covariance. The pairing with \(L_{-1}v\)
is the negative \(z\)-derivative of the original pairing, by
simultaneous translation and the vanishing translation term
at the primary at infinity. This identity can be proved before
taking the primary limits: simultaneous spectator translation
together with \(\partial_z\) commutes with each spectator
differential, since
\((\partial_z+\partial_w)f_z(w)=0\).
The additional translation of the exterior words has the same
finite-product bounds. Pass to the limit with the \(z\)-derivative
in distributions and then evaluate the derivative on the smooth
homogeneous power off zero. This avoids differentiating the
annular spin map in operator norm.

It follows that prefixing \(L_{-n}\) multiplies the reduced
coefficient by \((-1)^n((n-1)a-\beta+\ell)\) and lowers the
holomorphic exponent by \(n\). By \eqref{vir:null} a nonzero
\(M\) in \eqref{vir:threepowers} requires the vanishing of
\[
   \sum_\lambda A_\lambda
      \prod_i\left((\lambda_i-1)a-\beta+
                         \sum_{j>i}\lambda_j\right).
\]
Substitution of the coefficients and \(\beta=b-a-h\)
gives
\[
  10125\prod_{j\in\{4,6,16\}}
  \left[\left(b-a-\frac{j^2}{120}\right)^2
                       -\frac{4j^2(120a+1)}{120^2}\right].
\]
Consequently for \(a=h(x)\) the necessary conditions in
the holomorphic and antiholomorphic variables are
\begin{equation}\label{vir:constraint}
 \begin{aligned}
 \prod_{j\in\{-16,-6,-4,4,6,16\}}\big(b-h(x+j)\big)&=0,\\
 \prod_{j\in\{-16,-6,-4,4,6,16\}}\big(\bar b-h(\bar x+j)\big)&=0,
 \end{aligned}
\end{equation}
where \(\bar a=h(\bar x)\). These are necessary conditions on a
primary matrix element of an ordinary spin.

\subsection{Generation and norm convergence}

A one-contour deformation about zero also transfers \(L_n\)
on \(v\) to \(L_{-n}\) on \(u\) and the spin differential
\(z^{n+1}\partial_z+(n+1)h z^n\). With the physical
normalization this gives, for every signed \(n\),
\begin{equation}\label{vir:spincomm}
\begin{split}
 &\langle L_{-n}u,\sigma(z)v\rangle_{\rm phys}
       -\langle u,\sigma(z)L_nv\rangle_{\rm phys}\\
 &\quad=\big(z^{n+1}\partial_z+(n+1)h z^n\big)
                       \langle u,\sigma(z)v\rangle_{\rm phys}.
\end{split}
\end{equation}
For ordinary words compare circles on either side of \(z\)
using \eqref{vir:ward}. When the inputs are bounded-energy
eigenvectors, pass using graph approximation for these finitely
many modes and the bounded annular insertion. The external
ordinary-word approximations can be taken in strict subdisks
by factoring through damping. This lets the graph approximation
and the spin estimate hold on one fixed closed subannulus.
The \(z\)-derivative passes first in distributions and then
pointwise on the homogeneous powers. The barred identity follows
by complex conjugation. By induction on the sum of the
endpoint descendant levels, a vanishing primary matrix element
implies all matrix elements between the two corresponding
descendant modules vanish. Indeed a negative mode on one
endpoint transfers to a positive mode on the other plus a
derivative of a pairing with strictly lower total level.

Condition \eqref{vir:constraint} preserves the parity of each
Kac label \(x\) independently, since the shifts are even and
\(h\) depends only on \(x^2\). Thus annular spin multiplication
preserves the closed sum with both labels odd by
\eqref{vir:spincomm}, the orthogonal module expansion, and
boundedness of the annular maps. The vacuum has labels \((1,1)\).
Successive spin multiplications on increasing radii, with the
between-circle dilations, generate every ordinary word at distinct
nonzero radii. Such words are dense by norm continuity at
separated positions. Only the odd labels
\(1,3,7,9,13,19\) remain in either chirality. A joint primary
must have an integral weight difference by the rotation spectrum.
This gives the upper list
\begin{equation}\label{vir:upperlist}
 \{0,3\}^2\ \cup\ \{2/5,7/5\}^2
                  \cup\ \{(1/15,1/15),(2/3,2/3)\}.
\end{equation}
The list bounds possible sectors and leaves their existence and
primary multiplicities to be determined except where already
established.

Finally, for any \(V\in H\) and \(0<r<1\), write \(P_{e,j}\)
for the joint projection onto the eigenvalues \(e,j\) of \(E,J\).
Then
\begin{equation}\label{vir:series}
       D_rR_\theta V=\sum_{e,j}r^e e^{ij\theta}P_{e,j}V.
\end{equation}
Each sector in \eqref{vir:upperlist} contributes at most
\(O((1+b)^2)\) distinct pairs below energy \(b\), coming from
the two nonnegative descendant levels. Hence
\(\sum_{e,j}r_0^{2e}<\infty\) for \(r_0<1\), independently of
primary multiplicities. Cauchy--Schwarz and orthogonality give
convergence of the sum of the projected norms uniformly for
\(0<r\leq r_0\). To apply this to a shrinking spin cluster
restore the inverse per-spin scale factors. Pairing against
exterior spins and multiplication by additional separated
spins preserve the convergence, using \eqref{vir:insert} in
a smaller disk. The expansion has only dilation powers.

\section{Chiral path factorization}\label{paths:blocks}

Let \(L_a=L(4/5,a)\), let \(S=L_{1/15}\), and use
\[
 \mathcal A=\{0,3\}^2\cup\{2/5,7/5\}^2
              \cup\{(h,h),(2/3,2/3)\},\qquad h=1/15.
\]
For \(A=(a,\tilde a)\in\mathcal A\) write \(M_A\) for its primary
multiplicity space. The isotypic summand is
\(M_A\widehat\otimes L_a\widehat\otimes\overline{L_{\tilde a}}\),
where the two module factors are completed in radial norm. We use the
annular boundedness, mode transfer and joint spectrum established above.
In the depth argument we will also use the simplicity of the energy
\(2h\) space in each of the two nonzero charges and the fact that the
centered neutral pair after vacuum subtraction has energy at least
\(4/5\).

\subsection{The spin fusion graph}

Write \(a=h(x)=(x^2-1)/120\) and use the labels
\(x\in\{1,3,7,9,13,19\}\). The chiral Kac representatives, in that
order, are \((1,1),(2,3),(2,1),(1,3),(3,1),(4,1)\), with identification
\((r,s)\sim(5-r,6-s)\). The Virasoro minimal-model fusion rule gives
one intertwiner on an admissible triple and zero otherwise
\cite[Sec.~3, conditions (A1)--(A5)]{KrauelMarks}. Admissibility uses
representatives for which the three \(r\)'s and the three \(s\)'s
each satisfy strict triangle inequalities and have odd sum, respectively
below \(10\) and \(12\). Applied with one input \((2,3)\), this gives
\begin{equation}\label{paths:graph}
\begin{array}{c|l}
x & y\text{ in }S\text{ fused with }L_{h(x)}\\ \hline
1 &3\\
3 &1,3,7,9,13,19\\
7 &3,9\\
9 &3,7,13\\
13&3,9\\
19&3
\end{array}
\end{equation}

The spin null polynomial from the spectrum argument allows, in addition
to these edges, the unordered edges \(\{1,7\},\{7,13\},\{13,19\}\).
These are eliminated by a null at the first endpoint in each pair.
Let its weight be \(a\), let the opposite endpoint have weight \(b\),
and set \(t=a+h-b\). Prefixing \(L_{-k}\) to a descendant of level
\(\ell\) at the first endpoint multiplies the reduced coefficient by
\(t+\ell+(k-1)h\). At zero this is minus the spin differential of
index \(-k\) on the power \(z^{b-a-h-\ell}\). At infinity it is
the spin differential of index \(k\) on \(z^{a-b-h+\ell}\), by
adjunction. The opposite endpoint stays primary. The relevant nulls and
their resulting multipliers on the unwanted edge are
\[
\begin{array}{c|l|r}
\{x,y\}&\text{null in }L_{h(x)}&\text{multiplier}\\ \hline
\{1,7\}& L_{-1}&-1/3\\
\{7,13\}& L_{-1}^2-\tfrac65L_{-2}&44/45\\
\{13,19\}& L_{-1}^3-2(a+1)L_{-2}L_{-1}+a(a+1)L_{-3}
 &-5236/675
\end{array}
\]
The displayed vectors are killed by \(L_1,L_2\) by the Virasoro
commutators at the indicated weights and \(c=4/5\), so vanish in the
irreducible quotients. All three multipliers are nonzero. Applying the
same argument in the second chirality proves that physical spin
couplings can occur only along pairs of edges of \eqref{paths:graph}.

\subsection{Path products and changes of cut}

Choose each allowed chiral intertwiner with highest-to-highest
coefficient one at \(z=1\), evaluated on the highest vector of \(S\).
This normalization exists. If the coefficient vanished, commuting
modes through the spin would make all its finite-level matrix elements
zero by induction in the sum of endpoint levels. The intertwining
Jacobi identity with the conformal vector, taking residues for negative
modes on the spin, would then kill the full intertwiner. The same
recursion, in real Virasoro descendant bases, makes its coefficients
real on positive real coordinates.

For a physical spin of charge \(\epsilon\), write
\(C^{\epsilon}_{BA}:M_A\to M_B\) for the reduced primary coefficient.
This is a compression of the insertion across fixed radii on either
side of 1, with scalar radius factors removed, so is bounded. If
\(A=(a,\tilde a)\) and \(B=(b,\tilde b)\), the physical matrix between
any two fixed pairs of descendant levels is the corresponding level
matrix of
\begin{equation}\label{paths:matrix}
 C^{\epsilon}_{BA}\otimes Y_{ba}(z)
       \otimes\overline{Y_{\tilde b\tilde a}(z)}.
\end{equation}
Here the chiral maps are evaluated on the spin tops. When one edge
is forbidden the level matrix is zero. Indeed the two sides agree
on primary vectors. Their difference obeys the spin commutator in
both variables. Moving a negative mode to the opposite endpoint
uses a derivative or a positive mode there and reduces the sum of
the two endpoint levels. This proves the identity by induction.

For \(n\) spins at strictly increasing nonzero radii, put circular
cuts between their radii. Insert orthogonal projections through
level \(N\) independently in each chirality at each cut, retaining
the whole of every \(M_A\). These projections converge strongly to
the identity. The bounded annular maps give strong convergence of
the finite product with these projections inserted. In fixed physical
coordinates all factors of the intermediate disk radii cancel.
For a joint path \(A_0,\ldots,A_n\) from the vacuum and a primary
test \(u\in M_{A_n}\) at infinity, its coefficient is
\[
 \big\langle u,C^{\epsilon_n}_{A_n A_{n-1}}\cdots
                C^{\epsilon_1}_{A_1 A_0}\Omega\big\rangle .
\]
The remaining two factors are the truncated chiral chains. Gui's
absolute and locally uniform convergence for ordinary intertwiner
chains between finite-energy vectors takes each chain to its
analytic limit \cite[Theorem 2.2]{GuiI}. There are finitely many
paths for fixed \(n\), regardless of the dimensions of the \(M_A\).
The matrix element is thus a finite sum of chiral blocks times
conjugated chiral blocks. Their homogeneous degrees are \(b-nh\)
and \(\tilde b-nh\) when the output weights are \((b,\tilde b)\),
by telescoping the differences of weights in the chain.

Here are the analytic inputs for these blocks. The simple minimal
Virasoro algebra \(L_0\) at \(c=4/5\) satisfies the CFT type,
self-contragredience, complete reducibility of nonnegatively
gradable weak modules, and \(C_2\)-cofiniteness
assumptions of \cite[(0.4)--(0.6)]{GuiI}, as in the unitary
minimal-series case \(m=5\) of \cite[Sec.~8.1 and Theorem 8.1]{GuiII}.
Use the direct sum of intertwiner paths for multilinear blocks and
its continuation on the configuration cover
\cite[Proposition 2.3 and Theorem 2.4]{GuiI}. The positive transport
form of \cite[Theorem 8.1]{GuiII} gives metrics on the trivalent
spaces. With orthonormal trivalent bases the analytic elementary
braid and fusion matrices are unitary
\cite[(7.4), Corollaries 7.3 and 7.6]{GuiII}. This concerns the
actual continuation maps with the lifts of (7.4). For the positive
swap of \(i,j\), take \(\arg z_j<\arg z_i<\arg z_j+2\pi\).
The negative swap uses the reversed inequalities. Changing the logarithm
within a radial chamber contributes unit-modulus phases, since
weights are real and levels integral.

We use blocks on either side of a cut with their joining module
held fixed. For ordinary modules here the inputs are
\(C_1\)-cofinite with finitely generated contragredients by
cofiniteness and ordinary highest-weight duality. The finiteness
conditions are those of
\cite[Definition 1.5 and Propositions 1.7--1.8]{Mori}.
Grafting of rooted blocks is given by the series of projected
intermediate weights in the graft chart
\cite[Definition 3.6, Theorem 5.11 and Corollary 5.12]{Mori}.
It is natural for analytic continuation on both factors
\cite[Proposition 6.18, (6.11) and Theorem 6.19]{Mori}.
In the simple rational \(C_2\)-cofinite setting, decomposition
into simples turns the joining sum into the direct sum over
simple intermediate labels, with the trivalent paths obtained
by iterating that decomposition
\cite[Theorem 7.22, (7.30) and Sec.~7.4]{Mori}.
In particular an inside continuation with the outside held fixed
acts on just the inside block, and the outside move with the inside
fixed acts on just the outside block. At weight \(s\) the cut inserts
\(\sum_j e_{s,j}\otimes e^{s,j}\) for a basis and its restricted dual.
It is this contraction that is continued, in fixed local coordinates
and with the indicated logarithm lifts. When using the reciprocal
chart at infinity we use the primary coordinate factor and the
contragredient on the outgoing leg.

For the radial description, paths may be perturbed to meet one
equal-radius wall at a time, with distinct arguments. The braid
relation with spectators is the identity of
\cite[Theorem 2.8 and Proposition 2.11]{GuiI}. To use the unit-circle
form of the identity, scale the crossing radius to one, hold
arguments and lifts fixed, and move the other radii \(r\) to
\(r^s\) as \(s\downarrow0\). On either side the spectator order is
preserved up to the common limit. At the limit the points remain
distinct. The identity for all finite-energy inputs there gives an
identity of germs, by the derivative relation with \(L_{-1}\) on the
inputs \cite[(2.6)]{GuiI}. Continuing back gives the identity at
the initial wall, without taking a limit of a series on the wall.
Together with grafting this also gives the move inside a two-point
disk in an iterated chart. Thus the full path spaces for fixed
endpoints carry simultaneously unitarizable analytic continuation.
On scalar evaluation at the chosen endpoint and spin tops the
kernel in germs is invariant under continuation, so the scalar
space inherits the unitary quotient metric. These statements apply
to the full chiral spaces even if the physical coefficients use only
a subset of the joint paths.

Simultaneous translation of the spin positions leaves a matrix
element from the vacuum to a primary at infinity unchanged. The
translation generator kills the vacuum and its adjoint kills the
primary. This identity also holds for chiral vacuum-start blocks.
Near any separated configuration one may translate the origin
away from the points and their perpendicular bisectors so the
radii are distinct. Factorization there makes the physical
function real analytic. Single-valuedness of the original matrix
element then identifies that function with the continuation of
its local block expression on the real slice. Independence of
products of independent scalar block germs follows by complexifying
to independent left and right coordinates. In particular the
coefficient tensor is invariant under simultaneous continuation in
the two chiralities.

\subsection{Simple collision expansions}

Translate the origin close to a pair collision so that the pair
is innermost at a common nonzero limiting radius with the remaining
radii distinct and larger. Start on compatible lifts in an overlap
where the pair is at \(z,z+\delta\), with
\(0<|\delta|<|z|<|z+\delta|\) and \(|z|+|\delta|\) below every
spectator radius. In this chart Gui's product-to-iterate identity
applies at the pair vertex \cite[(7.15), Proposition 7.5]{GuiII}.
Absolute locally uniform convergence on the two sides, including
the sums over spectator levels, is supplied by
\cite[Theorems 2.2 and 2.6]{GuiI}. In the iterate chart, for each
group the outer radius about its first point is smaller than the
radius of that point about the origin. The outer radius plus the
center radius is smaller than the next center radius minus its
group outer radius. Here the groups are the pair and individual
spectators. The separations thus give the required chart, and
continuation identifies the expansions as germs near generic
points of the diagonal.

In that chart the pair exponents in either chirality are
\begin{equation}\label{paths:exponents}
 \alpha-2h+k,\qquad
 \alpha\in\{0,h,2/5,2/3,7/5,3\},\qquad k\in\mathbb Z_{\ge0}.
\end{equation}
After removing the initial power the series in the difference
coordinate converges to the center. There are finitely many
residue classes of exponents and no logarithms. For a physical
correlation, an isotypic pair projection gives precisely the
corresponding joint channel. One way to verify this is to use the
pair's norm expansion in its own disk. Its primary coefficients
and the Ward contour recursion determine the projected descendants
at every pair level. In each irreducible chiral module the same
recursion with the irreducible Gram form gives the unique normalized
iterate. Outside the cut the remaining spins act by bounded annular
maps, with the fixed-level matrices \eqref{paths:matrix}. Inserting
level projections at the cut and summing yields the same iterate
germ by the convergence and grafting just described. Translating
the pair center or varying the spectators then gives the same germ
identity on the overlapping charts. This identification is of full
channels, including descendants whose exponents coincide with
powers from other primary families.

\section{Finite depth and two-spin generation}\label{paths:depth}

We first record a bound for any nonzero single-valued matrix element
\(F\) in the chiral tensor space just constructed. Let its two
homogeneous degrees be \(b-nh\) and \(\tilde b-nh\). Suppose every
generic pair diagonal has separate lower exponents \(\gamma_{ij}\)
in both chiralities, with no logarithms. Then
\begin{equation}\label{paths:degree-bound}
 \min(b,\tilde b)\ \ge\ nh+\sum_{i<j}\gamma_{ij}.
\end{equation}
To prove this, express \(F\) as a tensor of minimal rank in the
two scalar factor spaces. In such an expression each family of
factors is linearly independent. Complexification makes the left
and right variables independent. In a collision chart the
coefficient of any left exponent below \(\gamma_{ij}\) is a
linear combination of the right factors with coefficients
holomorphic in the other left coordinates. It vanishes by the
channel expansion and uniqueness of the convergent
power series in each residue class. Independence of the right
germs then kills it for each individual left factor. One may use
fixed-midpoint charts and polarize the midpoints and spectators
as well. The corresponding statement holds for the right factors.
The two minimal factor spaces are invariant for pure continuation
because \(F\) is single valued. Each inherits the unitary metric
on its scalar path space.

Choose generic \(A,B\in\mathbb C^n\) so that the line
\(z_i=A_i+tB_i\) has one transverse pair collision at each
of its distinct collision times, all in the generic simple
diagonals, and is not in the zero set of all the left factors.
One can also take the \(B_i\)'s distinct. For a column \(f\) of
left factors in unitary coordinates, divide along this line by
\[
 \prod_{i<j}(z_i-z_j)^{\gamma_{ij}} .
\]
The norm of the resulting column is single valued, since its
monodromy is unitary times scalar phases. It is subharmonic, as
locally the norm of a holomorphic vector. At every finite collision
it is bounded by the lower exponent bound, hence extends
subharmonically. At infinity homogeneity gives the bound
\(O(|t|^{b-nh-\sum_{i<j}\gamma_{ij}})\), using the separate
configuration \(B+A/t\) in a fixed neighborhood of \(B\).
A nonnegative nonzero subharmonic function on the plane cannot
tend to zero at infinity by the maximum principle. This proves
the bound for \(b\), and the proof for \(\tilde b\) is identical.

Let \(V_n\) be the smallest closed reducing sum of Virasoro copies
containing all words of length at most \(n\), with \(V_0\) the
vacuum module. Each \(V_n\) has finite primary dimension. In fact
for each input copy, output label and spin charge the primary range
of one spin is at most one-dimensional by \eqref{paths:matrix},
uniformly in its position and the input descendant. This accounts
for the entire projected module by boundedness and mode transfer.
Appending one spin at distinct radii with an intervening dilation
generates the next word. Coincidences of radii at distinct positions
are obtained by norm continuity. Induction over word length gives
the finite-multiplicity assertion, and the union of the \(V_n\) is
dense by spin generation of the radial space.

If \(D_n=V_n\ominus V_{n-1}\) is nonzero, a primary bra there has
a nonzero matrix element \(F\) against some word of length \(n\).
Indeed, vanishing of every primary projection of such words in
\(D_n\) would imply vanishing of their descendant projections.
Testing a bra descendant applies positive modes to the word,
which act by the primary Ward differentials. Hence those projections
would be derivatives of zero. The chosen primary bra gives a zero
function on every word of shorter length.

We will use this last statement also for descendants of an ordinary
spin inserted into any shorter word tested against the bra. For a
descendant at zero, prefixing \(L_{-k}\), \(k\ge1\), moves the
mode to the spin spectators by the differential with vector field
\(w^{1-k}\) and a minus sign. The transformed vector field in the
reciprocal chart vanishes to order \(k+1\), so the other contour
kills the primary at infinity. In particular, if \(v\) is the
central descendant and \(G_v\) its shortened matrix element, then
\[
 G_{L_{-k}v}=-\sum_j
   \left(z_j^{1-k}\partial_{z_j}+(1-k)h z_j^{-k}\right)G_v .
\]
The formula is used first on the contour graph core for finite
descendants, taking derivatives distributionally away from
coincidences. Bounded maps across separated circles then
extend the zero functional to the whole spin module. The same
argument holds in the second chirality.

For the first depth bound fix a witnessing word with \(p\) plus
and \(m\) minus signs, \(p+m=n\). At an equal-charge pair,
the lowest charged channel is the opposite ordinary spin, by
simplicity of its charge space at energy \(2h\). Its whole
contribution vanishes by the shorter identity and the descendant
transfer. Charge excludes the vacuum and its family. The pair
projects to zero on every primary of type \((3,0)\) or \((0,3)\).
At the midpoint rotation by \(\pi\) exchanges the two equal
spins and changes the sign of that primary coefficient. The
coefficient at infinity is translation invariant, so it vanishes
for all pair positions. Applying positive-mode Ward differentials
gives zero for every descendant projection of the pair to these
families. From \(\mathcal A\) the remaining two primary weights
are individually at least \(2/5\). For an opposite-charge pair
nonnegativity gives the separate lower exponent \(-2h\).
The equal-charge lower exponent is \(2/5-2h=4/15\). Substitution
in \eqref{paths:degree-bound} gives
\begin{equation}\label{paths:first-depth}
 \begin{split}
 15\min(b,\tilde b)&\ge
 n+4\left(\binom p2+\binom m2\right)-2pm\\
 &=\frac{n^2+3(p-m)^2}{2}-n .
 \end{split}
\end{equation}
Since both primary weights are at most 3, this excludes every
first appearance with \(n>10\), and \(V_{10}\) is the whole space.

For \(n\ge3\), the right side of \eqref{paths:first-depth} is
at least 3, excluding a first appearance of \((h,h)\).
At length two the charged copies at that weight are already
accounted for by the two ordinary spins. A neutral pair, after
vacuum subtraction, has centered energy at least \(4/5\).
Its projection on any neutral primary of weights \((h,h)\)
therefore vanishes. Translation invariance and the positive-mode
Ward recursion extend the vanishing to all positions and all
descendants. Thus every copy of \((h,h)\) is already in \(V_1\).

Now take a witnessing word for \(D_n\), \(n\ge3\).
At any pair, both original spin modules give zero by the
shorter-word identity and descendant transfer, whichever pair
charges occur. If either pair weight is zero, both lie in
\(\{0,3\}\). Place the midpoint at zero, with the nearest spectator
separated from the pair by a circular annulus and with spectator
radii distinct. By \eqref{paths:graph}, insertion of the nearest
spectator sends the entire projected pair in this channel into the
spin isotypic space: both 0 and 3 fuse with \(S\) only into \(S\).
The other spectators annihilate the resulting spin space by the
shorter identity and descendant transfer, now using length
\(n-2\). These removals use bounded maps on the norm-convergent
isotypic projections. They hold on the simple collision charts
and give separate lower exponents \(4/15\) for every pair.
Hence \eqref{paths:degree-bound} gives
\begin{equation}\label{paths:second-depth}
 15\min(b,\tilde b)\ge n+4\binom n2=2n^2-n .
\end{equation}
If the output is \((3,3)\), the last spin in any distinct-radius
word has only the spin isotypic space as a predecessor by
\eqref{paths:graph}. The projection of the shorter word there,
followed by that last spin, pairs to zero with the primary by
the length-two identity and descendant transfer. This excludes
\((3,3)\), and \eqref{paths:second-depth} already excludes
\((3,0)\) and \((0,3)\). The bound now leaves only
\(n=3\) and \((b,\tilde b)=(7/5,7/5)\). At length three the
predecessor to \(7/5\) on either side is \(h\) or \(2/3\).
The joint spectrum makes the two possibilities diagonal and
the spin channel has been removed. Thus every pair has
separate lower exponents \(2/3-2h=8/15\).
Equation \eqref{paths:degree-bound} would give
\(21\ge 3+3\cdot8=27\), a contradiction. We have proved
\(V_2=H\).

In each joint label the primary projection of a two-spin word
is determined by one constant vector per ordered charge pair.
In a centered chart the coordinate factors follow from dilation
and rotation. Translation to arbitrary centers is valid by the
primary condition on the test at infinity. Exchange of the pair
multiplies its coefficient by \((-1)^{b-\tilde b}\). Hence the
two orders of the neutral pair give proportional vectors and
the equal-charge projections vanish at odd spin.
A direction orthogonal to all these vectors has zero descendant
projections by Ward transfer. Outside the vacuum and the original
spins, primary multiplicities are consequently at most three for
even spin and at most one for odd spin.

\section{The four-spin braid orbit and the exact spectrum}
\label{paths:orbit}

For four identical chiral spin inputs and vacuum output, label
the first pair channel by its weight
\[
             a\in\{0,3,2/5,7/5,h,2/3\}.
\]
Each weight determines exactly one path by \eqref{paths:graph}
and the vacuum endpoints. In the chart \((0,z,1,\infty)\)
each path has leading power \(z^{a-2h}\) with nonzero coefficient.
This follows from the highest-normalized vertices and the use of
the primary coordinate factor at infinity. Distinct real leading
powers imply independence: in any linear relation, the nonzero
term of least leading power cannot cancel. In particular the
scalar chiral space has dimension six. Let \(f\) be the column
of these blocks in a unitary path basis, obtained by rescaling
the pair-channel basis.

Let \(R\) and \(T\) denote the analytic counterclockwise exchanges
of strands \(1,2\) and \(2,3\), respectively, with strand four
exterior. They satisfy the braid relation. In the pair basis
\begin{equation}\label{paths:twist}
 R e_a=r_a e_a,\qquad r_a=\exp\big(\pi i(a-2h)\big),
      \qquad (RT)^3=\exp(-4\pi i h)I .
\end{equation}
For the first identity, exchange is inside the pair cut and hence
acts separately on the one-dimensional joining vertex. Chiral
skew exchange in the iterate
\cite[(1.31)--(1.32) and Proposition 2.9]{GuiI}
gives the scalar by turning the leading difference power
counterclockwise at fixed midpoint. Translation on the resulting
top has trivial top coefficient. For the last identity, place
strand four at infinity with its primary factor and rotate the
first three strands as a rigid group once. This is the central
full twist of three strands. The output of these three strands
has weight \(h\), so their degree in physical coordinates is
\(h-3h=-2h\). Thus the rotation gives the stated phase.
These eigenvalues of \(R\) are distinct, and the only pairs of
opposite eigenvalues are those at weights \((0,3)\) and
\((2/5,7/5)\).

Consider lattice four-spin correlators with two plus and two
minus labels. Color reversal makes each depend on just its
partition into equal-charge pairs. Denote the partitions by
\(s=12|34\), \(t=13|24\), \(u=14|23\). Each correlator is
uniquely of the form \(f^*M_j f\) for \(j=s,t,u\), by
independence of the chiral germs and polarization. Conjugation
by braid generators permutes the coefficient matrices because
the real-slice functions are single valued with the corresponding
relabeled charges. The generator \(R\) fixes \(s\) and exchanges
\(t,u\). The generator \(T\) exchanges \(s,t\) and fixes \(u\).

The coefficient with holomorphic and antiholomorphic weights
\((a,b)\) at the first pair cut is the primary pairing of the two
pair-projection vectors with nonzero chiral normalization factors.
Indeed one can cut between the first pair and its complementary
pair, inserting the isotypic projection on that annulus.
The level matrices in \eqref{paths:matrix} give the pair
coefficient then all its descendants. If the exterior pair is
the radial reflection of the first with conjugate charges, the
primary pairing is the squared norm of the primary projection.
The exterior reflected order is used in taking the pairing.
The primary coordinate factors, as well as rescalings to the
unitary path basis, are nonzero. Thus for the reflected assignment
the corresponding matrix entry vanishes exactly when that pair
has zero primary projection. No comparison of raw powers from
different descendant series is needed. A nonzero entry in any
assignment requires that the joint label occur, up to transposing
left and right indices in \(f^*M_j f\).

Only the joint label \((h,h)\) can contribute to the row or
column at \(e_h\). Its two primaries are the ordinary charged
spins, so \(M_t,M_u\) have zero row and column there by
neutrality of the first pair. In \(M_s\) the row and column at
\(e_h\) have only the diagonal entry \(\lambda\ne0\). The
equal-charge triple coefficient gives a nonzero spin projection
of the first pair, and reflecting with conjugate charges gives
a nonzero pairing in the assignment \(s\).

Define
\[
 E_j=\{v:M_k v=\lambda\delta_{jk}v
                      \text{ for each }k=s,t,u\}.
\]
The sum of the \(E_j\)'s is direct, since applying \(M_k\)
extracts its \(k\)-component times \(\lambda\). They are
permuted by the two braid generators and \(e_h\in E_s\).
Their common dimension is either one or two. If it were one,
\(R\) on their three-dimensional invariant sum would have
eigenvalue \(r_h\) and a pair of opposite eigenvalues, from
the two exchanged lines. Its weights would be
\(h,b,b+\ell\), where \((b,\ell)\) is \((0,3)\) or \((2/5,1)\).
The restrictions of \(R,T\) are conjugate by the braid relation.
Taking determinants in \eqref{paths:twist} gives
\[
 \exp\big(6\pi i(h+2b+\ell-6h)\big)=\exp(-12\pi i h).
\]
This requires \(12b+6\ell-18h\) to be an even integer. The
values \(84/5\) and \(48/5\) both fail.

It follows that the direct sum exhausts all six dimensions.
The spectrum of \(R\) on \(E_t\oplus E_u\) is symmetric under
sign, since \(R\) exchanges these two spaces. Therefore this
spectrum consists of the two opposite pairs, and \(E_s\)
is spanned by \(e_h,e_{2/3}\). Each \(M_j\) is \(\lambda\)
times the corresponding direct-sum projection. In particular
\(M_s\) is supported just on the two indicated diagonal entries.
On the other four coordinates, \(R^2\) preserves each of
\(E_t,E_u\) and splits them into their intersections with
the doublets \((0,3)\) and \((2/5,7/5)\). The two values
of \(R^2\) on these doublets are distinct. On each doublet
\(R\) exchanges the two intersections, so both are lines.
Each line has both coordinates nonzero, since an eigenline
of \(R\) would be fixed. The projection onto one along the
other has all four entries nonzero, as its range vector and
its linear functional killing the other line both have nonzero
coordinates. Thus \(M_t\) and \(M_u\) each have all four
entries nonzero in each of these two doublets.

The reflected neutral pair assignment is one of \(t,u\).
It follows that the neutral pair projects nontrivially onto
every label in \(\{0,3\}^2\) and \(\{2/5,7/5\}^2\) and
has zero projection on the other two labels. Its two charge
orders give proportional primary vectors by exchange. In the
reflected charged assignment \(s\), the equal pairs project
only to \((h,h)\) and \((2/3,2/3)\), nontrivially to both.
Color reversal gives nonzero projected vectors from both
equal-charge pairs, whose charges are distinct. Since two
spins generate and Ward transfer tests whole modules, these
pair ranks give all multiplicities. They include the vacuum
and the original spins, which also occur in the two-spin
projections. In particular the exact unshifted radial
character, with \(\chi_a\) the irreducible trace without its
\(-c/24\) shift, is
\begin{equation}\label{paths:character}
 |\chi_0+\chi_3|^2+|\chi_{2/5}+\chi_{7/5}|^2
       +2|\chi_h|^2+2|\chi_{2/3}|^2 .
\end{equation}
This is the \(D_4\) multiplicity pattern of the plane
spin-generated representation.

\section{Uniqueness of the separated spin moments}
\label{paths:uniqueness}

Fix unit two-point normalization and the same-sign triple
coefficient \(g\) for both signs. The full two- and three-point
data follow by charge conservation, reversal and primary
covariance. For higher moments use the scalar germs of the
vacuum-to-vacuum chiral path space of \(n\) copies of \(S\)
and its conjugate, with the full primary position factors.
Impose single-valuedness on the separated configuration space.
For every equal-charge pair, at \(x,x+\delta\), permit only the
joint channels \((h,h)\) and \((2/3,2/3)\). At the joint
power \((-h,-h)\) prescribe the coefficient
\begin{equation}\label{paths:spin-recursion}
 g\,F_{n-1}(\ldots,\sigma^{-\epsilon}(x),\ldots),
             \qquad (\epsilon,\epsilon)\longmapsto -\epsilon .
\end{equation}
This prescribes the entire spin channel. Indeed \(h\) has a
distinct residue modulo integers among the outcomes in
\eqref{paths:exponents}, so the channel can be isolated by
continuation of the two variables independently. In either
chirality the pair intertwiner into \(S\) is unique up to
scalar. With its top fixed, each descendant coefficient is
obtained by testing positive modes and inverting the
irreducible descendant Gram form at that level. The matrix
element of the resulting descendant at \(x\) is obtained
from the lower spin moment by moving its negative modes to
the spectators using the primary Ward differentials. This
holds on both sides of the channel, including terms with
positive level on only one side. Equivalently, the convergence
in the pair chart identifies the spin channel by grafting its
fixed inner pair vertex to that lower matrix element.
The physical spin moments obey these conditions by
Section~\ref{paths:orbit}. In particular, the unit opposite-charge
two-point pairing identifies the coefficient into the opposite
spin with the same-sign triple coefficient.

For any difference of two candidate moments with the same
lower data, the entire \((h,h)\) term cancels at each
equal-charge diagonal. The separate lower exponents there are
\(2/3-2h=8/15\). Every other pair has separate lower exponents
\(-2h=-2/15\). These conditions on the tensor give the same
bounds on its minimal scalar factors by the polarization
argument for \eqref{paths:degree-bound}. If the difference
were nonzero then, with vacuum output and \(p\) plus and \(m\)
minus charges, \eqref{paths:degree-bound} would require
\[
 \begin{split}
 0&\ge n+8\left(\binom p2+\binom m2\right)-2pm\\
   &=\tfrac32 n(n-2)+\tfrac52(p-m)^2 .
 \end{split}
\]
This is impossible for \(n>2\). Induction from the prescribed
low moments gives uniqueness for every charge ordering and
every separated configuration. It also gives a linear
reconstruction at each fixed \(n\). Single-valuedness and the
prescribed collision coefficients are linear equations on a
finite-dimensional tensor space. Rows from these conditions
span a finite-dimensional dual space, so a finite subset of
independent rows suffices. This prescription uses exact chiral
data.

The comparison criterion concerns analytic scalar functions.
In particular, a reference full field algebra whose conformal
vector on each side is the Virasoro one can use its sphere
vacuum products for the comparison. If its spin tops have
weights \((h,h)\), its products and iterates decompose into
ordinary Virasoro intertwiner paths upon projecting to
irreducible Virasoro summands. With finitely many such summands,
convergent full field products and single-valued sphere
correlations supply the same scalar tensor spaces. When the
reference has the same equal-charge channel restriction and
normalized two- and three-point data, the proof applies
directly. The unitarity used in the comparison is the
analytic unitarity of the chiral Virasoro block spaces. The
reference can be used with its algebraic vacuum functional
and nondegenerate two-point pairing.

\section{Comparison with the Potts full field algebra}\label{match:reference}

\subsection{The reference and its normalizations}

We fix the reference algebra before choosing bases in its primary
spaces. Put \(h=1/15\), \(p=2/3\) and let \(g=K>0\) be the lattice
equal-charge triple constant of Section~\ref{rad:fk}. Write
\[
 W=L_0\oplus L_3,\qquad
 \mathcal F=\bigoplus_{M\in{\rm Irr}(W)} M\otimes M'.
\]
Both summands in \(W\) use the same conformal vector. The left factor
gives the charge of a bulk summand. The right factor is its dual.
Here are the precise algebraic inputs.
\begin{enumerate}
\item The simple Potts extension is rational, of CFT type and
\(C_2\)-cofinite. We use the identification at level three in
\cite[Section~5.2]{DLY}, with the opening of Section~5 and
Conjecture~4.6(3) there, in its proved case \(k=3\).
By \cite[Theorem~1.1 and Section~3, Table~B]{Miy}, the simple modules
restrict to \(W\), \(L_{2/5}\oplus L_{7/5}\), two copies of \(L_h\)
and two of \(L_p\), respectively. At each repeated weight the modules
are distinguished by opposite charges and are contragredient.
Fusion respects addition of charges modulo three.
\item Use the nondegenerate intertwiner pairings of
\cite[Theorem~3.4]{HK}, their dual bases in Proposition~3.6 and the
product on page~59 of that version, with Theorem~3.8. The vacuum is
self-dual. Nonvacuum simple modules have positive lowest weights.
These properties and the rationality and finiteness just recalled
supply the hypotheses of that construction. Throughout, take the
vacuum coefficient of the resulting product to evaluate a correlation.
In particular the vacuum-output chiral intertwiner of a simple module
and its dual evaluates nontrivially on dual lowest vectors. Its dual
intertwiner has nonzero coefficient by \cite[Lemma~3.5]{HK}.
Only this nonvanishing is needed before normalizing the spins.
\end{enumerate}

The restriction to Virasoro therefore gives exactly the primary lines
of Section~\ref{paths:orbit}, including charge. Restriction of each
chiral vertex to fixed Virasoro inputs and projection to a summand of
its output gives a Virasoro intertwiner, by the Jacobi identity with
the common conformal vector. The sums over summands are finite.
Consequently the scalar reference amplitudes are single-valued tensors
in the same path spaces used in Section~\ref{paths:blocks}. In real
highest-weight conventions the right-hand factors are conjugate paths
at physical points, with any complex constants absorbed into the tensor.
This argument requires no Hilbert completion of the reference algebra.

Choose spin tops \(s_+,s_-\) of the two charges with unit two-point
coefficient. Write \(b_+\) and \(b_-\) for the two all-equal triple
coefficients in the standard scalar frame \(0,1,\infty\).

\begin{lemma}\label{match:triple}
One has \(b_+b_-=g^2\). A reciprocal rescaling of the two spin tops
makes all ordered spin moments of the two theories equal.
\end{lemma}
\begin{proof}
Write \(F\) for the lattice moment with charges \(++--\) and \(H\)
for its reference counterpart, in the same coordinates. Consider
\[
                   D=g^2 H-b_+ b_- F.
\]
In the first pair the only allowed joint weights are \((h,h)\)
and \((p,p)\), since charge is nonzero and the two lowest charged
types are the only ones. The whole \((h,h)\) channel of \(H\) has
coefficient \(b_+b_-\) in the normalized block. Indeed the outgoing
spin is the negative one, with incoming dual the positive one,
and the remaining triple has three negative charges. Its descendants
are determined by the chiral Ward transfer. For \(F\) the coefficient
is \(g^2\). The same calculation in the last pair cancels that
channel there as well. This cancellation does not require either
reference coefficient to be nonzero.

For \(D\), the two equal pairs thus have lower exponent
\(p-2h=8/15\) separately on each side, and the four other pairs have
lower exponent \(-2h=-2/15\). The sum is \(8/15\). A nonzero
vacuum amplitude of degree \(-4/15\) in each variable group would
contradict \eqref{paths:degree-bound}. Hence \(D=0\). At an opposite
pair both vacuum coefficients equal one, with the same nonzero
remaining two-point function. It follows that \(b_+b_-=g^2\) and
\(F=H\).

Now choose \(u^3=g/b_+\) and replace \(s_\pm\) by \(u^{\pm1}s_\pm\).
The two triple coefficients become \(g\), and the three choices
differ by a colour rotation. In either theory an equal pair has
the spin recursion \eqref{paths:spin-recursion}, by the common
two-point and three-point data. The uniqueness argument of
Section~\ref{paths:uniqueness} applies for every word length.
\end{proof}

\subsection{Recovering a common basis and all products}

Take a joint primary label \(I=(b,\tilde b,k)\) where \(k\) is the
charge. In the neutral case choose the ordered pair \(+,-\) in
coordinates \(0,\delta\). For \(k\ne0\) take the equal pair
\((-k,-k)\). Denote its primary coefficient by \(v_I\) on the
spin side, with the two powers of separation stripped off, and by
\(w_I\) on the reference side. The four-point pairing of this
coefficient with the corresponding dual test is nonzero on the spin
side by Section~\ref{paths:orbit}. Lemma~\ref{match:triple} gives
the same entry on the reference side. Indeed the two-sided scalar
paths are independent by polarization, even if different primary
families contribute to the same pair of powers in a series.
In particular \(w_I\ne0\).

Define the map by \(v_I\mapsto w_I\) and extend by the two Virasoro
actions. The modules are the same irreducible quotients at each
weight and charge. This gives an isomorphism on finite-energy vectors.
It preserves the vacuum, the two normalized spins and the stress
descendants. Any other probe onto the same line has coefficient
given by the ratio of two four-point entries with one fixed dual
test. These ratios coincide, so the assignment is independent of
which exterior test is used.

We specify the incoming convention for the three-leg coefficients.
In the reciprocal coordinate at infinity, reflection of the neutral
probe \(+(0),-(t)\) for \(0<t<1\) gives \(-(0),+(t)\). Exchanging
the two inputs gives the factor \((-1)^{b-\tilde b}\) on the
primary coefficient. This follows by rotating their displacement
through a half-turn in the centered chart. The two charged probes
are dual, have equal reflected norms and have spin zero. Thus after
division by reflected norms the second incoming leg dual to a unit
probe is \((-1)^{b-\tilde b}\) times the opposite unit probe.
Explicitly, with the same ordered probes on both sides, the unit
vectors satisfy \(u_{b,\tilde b,k}^{\vee}
=(-1)^{b-\tilde b}u_{b,\tilde b,-k}\).
The sign affects the weight-three currents and the two off-diagonal
thermal fields. In particular, when computing an output coefficient
from an amplitude one has to use the incoming dual.

To see directly why this gives local products, expand one small
ordered pair with all other ordinary spins separated. Use the
convergent radial expansion from Section~\ref{vir:spectrum}. At
joint powers \((b-2h,\tilde b-2h)\), subtract the contributions of
proper descendants in order of increasing total primary weight. Their
top weights have strictly smaller sum. Each subtraction is determined
by the inverse Gram form on the irreducible quotient and Ward
derivatives of the previously extracted amplitude. For instance,
a level-one thermal descendant can contribute at the same power as
a primary of chiral weight \(7/5\). The angular variable separates
different spins at equal total degree. There are just finitely many
terms to subtract at a prescribed degree. By induction the resulting
coefficient against ordinary spin spectators equals the corresponding
reference amplitude.

After the first extraction this is an identity of functions in the
remaining open configuration space. Extract another pair in a
disjoint disk. The convergent reference composition gives the same
coefficient prescription on this function. Repeating the procedure
identifies amplitudes with arbitrary primary insertions. In particular
a three-primary coefficient is determined by at most six ordinary
spins. Inserting descendants amounts to the two chiral contour
operations in these charts. Order independence in disjoint disks
follows from absolute multiple composition on the reference side
\cite[Definition~1.7(3)]{HK}. All limits here are successive continuum
coefficient extractions. Finally, matrix elements against the incoming
duals determine each output vector in its finite-dimensional grade.
This proves Theorem~\ref{main:three}.

\section{Which primary couplings occur?}\label{match:support}

For clarity we give the support of the products. Write \(1,J,e,f,s,p\)
for the chiral labels of weights \(0,3,2/5,7/5,1/15,2/3\), respectively.
Put \(G=\{1,J\}^2\), \(K_0=(J,J)\), \(E=(e,e)\), \(E_g=gE\).
The letters \(g,l\) in this section denote elements of \(G\).
Use \(S_\alpha,P_\alpha\) for the two charged types, with
\(\alpha=\pm1\). A sum lists primary channels having a nonzero
coefficient in the common basis just constructed.
\[
\begin{array}{ll}
 g\times l=gl & g\times E_l=E_{gl}\\
 g\times X_\alpha=X_\alpha\quad(X=S,P)
       & E_g\times E_l=gl+E_{glK_0}\\
 E_g\times P_\alpha=S_\alpha & E_g\times S_\alpha=S_\alpha+P_\alpha\\
 S_\alpha\times S_\alpha=S_{-\alpha}+P_{-\alpha}
       & S_\alpha\times S_{-\alpha}=\sum_{g\in G}(g+E_g)\\
 P_\alpha\times P_\alpha=P_{-\alpha}
       & P_\alpha\times P_{-\alpha}=\sum_{g\in G}g\\
 P_\alpha\times S_\alpha=S_{-\alpha}
       & P_\alpha\times S_{-\alpha}=\sum_{g\in G}E_g .
\end{array}
\]
The support follows by restricting the chiral fusion rule in
Section~\ref{paths:blocks} to the displayed joint labels and adding
charges, together with the following nonvanishing tests. In one
chirality \(J\) acts by an involution exchanging \(e,f\) and fixing
\(s,p\). The possibilities include
\(e^2=1+f,\ ep=s,\ es=s+p,\ p^2=1+p+J,\ ps=e+s+f\), and
\(s^2\) contains all six labels.

First, any two primaries \(X,Y\) have at least one nonzero channel.
The four-point test against their two duals has a nonzero vacuum
coefficient in the cut pairing each with its dual. An empty \(XY\)
channel would make that test identically zero. Here and below, cuts
may be changed by the convergent product and iterate identities of the
reference algebra, decomposed into simple Virasoro paths. A single
allowed output must therefore occur. In particular the \(G\) action
has no zero edges. If \(X\times Y\) contains \(Z\), use the four fields
\(g,X,Y,(gZ)^\vee\), where \(\vee\) denotes incoming duality.
In the \(XY\) channel the coefficient through \(Z\) is nonzero.
No other intermediate can contribute to this test, since multiplication
by \(g\) permutes the charge-resolved primaries.
In the \(gX\) channel the unique intermediate field forces \(gZ\)
in \((gX)\times Y\). The reverse implication uses \(g^2=1\).
Moving legs in a three-point amplitude and applying this action to
the two spin products from Section~\ref{paths:orbit} and the unique
outputs gives all entries except the second term in \(E\times E\).

If that term were absent, the identical \(E\) four-point function
would have only the chiral vacuum line in each factor. By polarization
each adjacent braid on the first three insertions preserves that line.
The first braid acts by \(r=\exp(-2\pi i\,2/5)\), and the braid relation
gives the same eigenvalue for the second. The full twist of the three
insertions would therefore act by \(r^6\), whereas homogeneity gives
\(\exp(-4\pi i\,2/5)\). These phases differ. Thus \(E_{K_0}\)
occurs, and the \(G\) action finishes the table.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical arguments
and with drafting and editing this manuscript. The additional checks by
AI agents were informal.

\end{document}